\documentclass[10pt,a4paper]{article}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,tikz,microtype,enumitem}
\definecolor{sea}{HTML}{02665C}
\definecolor{rust}{HTML}{AE421C}
\definecolor{navy}{HTML}{1E3D59}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea]{hyperref}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=1.7em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\Av}{\operatorname{Av}}
\hypersetup{pdftitle={Monotone subsequence counts and nonrationality in principal permutation classes}}
\begin{document}
\markboth{Permutation patterns}{\small Monotone subsequences and principal classes\hfill}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Monotone subsequence counts and\\[3pt]
nonrationality in principal permutation classes}\par
\vspace{7pt}
{\small\itshape This preliminary version will be revised further before submission to a journal.\par}
\vspace{7pt}
\begin{minipage}{0.91\linewidth}
\small
\textbf{AI acknowledgment.} OpenAI's ChatGPT was used extensively to develop the
mathematical results and proofs, search the literature, write and run
computational checks, and draft and revise the manuscript.
\end{minipage}
\end{center}

\begin{abstract}
For fixed $k\ge4$ and $r\ge0$, the ordinary generating function
for permutations with exactly $r$ increasing subsequences of length
$k$ is D-finite and transcendental. The proof uses rational
constant terms and sections modulo primes. It settles the odd
lengths $k\ge5$ for positive $r$, where the existing coefficient
estimates are compatible with algebraicity.
Let $a_n(p)$ and $b_n(p)$ count permutations of length $n$ with
zero and one occurrence of $p$, respectively.
For every monotone pattern of length at least three, $b_n(p)/a_n(p)$
has a positive limit. For $1234$ the limit is $0.503931\ldots$.
Its exact evaluation disproves the conjectured value $1/2$ of
Conway and Guttmann.
For $p=\alpha\oplus1\oplus\beta$ with both outer parts nonempty,
we inject the length-$n$ avoiders into skew indecomposable
avoiders of length $n+1$, extending a comparison due to B\'ona.
For every such $p$ both generating functions are nonrational and
$a_n(p)=O(L_p^n n^{-3/2})$, where $L_p$ is the growth rate of
the avoidance class.
\end{abstract}

\section{Introduction}

How much does the count of permutations change when we insist on
seeing a forbidden pattern exactly once? The increasing pattern $123$
gives a particularly simple answer. If
$C(z)=(1-\sqrt{1-4z})/(2z)$ is the Catalan generating function,
then $C(z)$ counts permutations avoiding $123$ and $z^3 C(z)^6$
counts those containing $123$ exactly once, by Noonan's formula
\cite{Noonan}. In particular the ratio of the two counts, with
avoidance in the denominator, tends to $3$. For $1234$ the ratio
also tends to a limit. Its value differs from the conjectured
$1/2$ by less than $0.004$.

An occurrence of a permutation $p$ of length $k$ in $\pi$ is a choice
of indices $i_1<\cdots<i_k$ for which
$\pi_{i_1},\ldots,\pi_{i_k}$ have the same relative order as $p$.
Overlapping choices count separately. Let $\Av_n(p)$ be the set
of length-$n$ permutations avoiding $p$, called the $p$-avoiders.
The union of these sets is a \emph{principal permutation class}.
Write $a_n(p)=|\Av_n(p)|$ and let $b_n(p)$ count permutations of
length $n$ with exactly one occurrence of $p$. We consider the
ordinary generating functions
\[
  A_p(z)=\sum_{n\ge0}a_n(p)z^n,\qquad
  B_p(z)=\sum_{n\ge0}b_n(p)z^n.
\]
We use the usual hierarchy of rational, algebraic and D-finite
series. Algebraic means satisfying a nontrivial polynomial equation
over $\mathbb C(z)$. A series is D-finite if it satisfies a nonzero
homogeneous linear differential equation with polynomial coefficients.

\subsection*{A prescribed number of monotone subsequences}
Let $\iota_k=12\cdots k$, put $h=k-1$ and set
$\gamma=(h^2-1)/2$. For avoidance, D-finiteness of
$A_{\iota_k}$ is due to Gessel \cite{Gessel}, and transcendence for
$k\ge4$ is also known \cite[Section~1.4.2]{Vatter}. Prescribing the
number of occurrences is part of the enumeration program of
Noonan and Zeilberger \cite{NZ}.

Regev's estimate \cite{Regev} and the comparison
of B\'ona and Burstein \cite{BB} give, for $k\ge3$,
\begin{equation}\label{eq:regev}
 a_n(\iota_k)\sim C_h h^{2n}n^{-\gamma},\qquad
 b_n(\iota_k)=\Theta_h(h^{2n}n^{-\gamma})
\end{equation}
with $C_h>0$. When $k\ge4$ is even, $\gamma$ is a positive integer.
Differentiating $B_{\iota_k}$ exactly $\gamma-1$ times gives
logarithmic growth at $h^{-2}$, impossible for an algebraic function.
This explains the parity condition in the transcendence theorem
of B\'ona and Burstein \cite[Theorem~6.2]{BB}. For $k=5$ the order $16^n n^{-15/2}$ is
consistent with an algebraic singularity. Waite \cite{Waite}
extended the parity-dependent conclusions to any fixed number
of occurrences. We remove the parity condition by studying
coefficients in arithmetic progressions.

\begin{theorem}\label{th:fixed}
Let $p$ be the increasing or decreasing permutation of length $k\ge3$.
For each fixed $r\ge0$, the ordinary generating function counting
permutations with exactly $r$ occurrences of $p$ is D-finite.
It is transcendental for $k\ge4$.
\end{theorem}

\begin{theorem}\label{th:mono}
For every monotone pattern $p$ of length $k\ge3$, there is a
constant $c_k>0$ such that $b_n(p)\sim c_k a_n(p)$.
Writing $\varphi=(1+\sqrt5)/2$, we have
\begin{equation}\label{eq:c4}
 c_4=74-\frac{608\sqrt3}{5\pi}
          -\frac{816\log\varphi}{5\pi\sqrt{15}}
     =0.50393101747343\ldots .
\end{equation}
\end{theorem}

Conway and Guttmann \cite[Section~5.1]{CG} conjectured that $c_4=1/2$.
They used $200$ terms of the two sequences. Even at $n=200$ the
ratio is about $0.5508$, and the small difference between the
actual and conjectured limits is difficult to detect numerically.
The value in \eqref{eq:c4} is transcendental. We also give a disproof
using only a restricted family of permutations.

\subsection*{Principal classes}
The direct sum $\alpha\oplus\beta$ places a copy of $\alpha$ to
the left of and below a copy of $\beta$ in the permutation plot,
whose coordinates are position and value. The skew sum
$\alpha\ominus\beta$ puts the first copy to the left of and above
the second. We call a permutation \emph{sum indecomposable} or
\emph{skew indecomposable} if it admits no corresponding split
into nonempty parts. Factoring a permutation at all its skew cuts
gives its \emph{skew blocks}. Write $i_n(p)$ for the number of
nonempty skew indecomposable $p$-avoiders of length $n$.

For $|p|\ge2$ write $L_p=\lim_{n\to\infty}a_n(p)^{1/n}$ and
$R_p=1/L_p$, the radius of $A_p$. This limit exists and is finite
by Arratia's argument and the Marcus--Tardos theorem
\cite{Arratia,MT}. We turn to the following conjecture.

\medskip\noindent
\textbf{Principal-class conjecture.}
For every pattern $p$ of length at least three, $A_p$ is nonrational.

\medskip
B\'ona \cite{B20} proved the conjecture except possibly when the
first and last entries of $p$ are its two extreme values. Reversing
positions if needed, we may therefore focus on $p=1\oplus q\oplus1$.
B\'ona withdrew an earlier preprint proposing a proof in general
\cite{withdrawn}. In a recent preprint \cite[Theorem~5.1]{B26}
he treats nonempty sum indecomposable $q$. For $|q|\ge2$ his
injection gives $a_n(p)\le i_{n+1}(p)$ and hence nonrationality.
Applying the construction to arbitrary lists of nonempty avoiders
gives $A_p(R_p)<2$. For $q=1$ the Catalan formula gives equality
in both comparisons.
We prove the same coefficient comparison when
$q$ has a singleton direct summand, even for decomposable $q$.
It suffices that $p$ have a singleton summand between two nonempty
parts.

\begin{theorem}\label{th:singleton}
Suppose $p=\alpha\oplus1\oplus\beta$ with $\alpha,\beta$ nonempty.
Then
\[
 a_n(p)\le i_{n+1}(p),\qquad
 a_n(p)=O_p\big(L_p^n(n+1)^{-3/2}\big).
\]
Both $A_p$ and $B_p$ are nonrational. If $|p|\ge4$ then
$A_p(R_p)<4/3$.
\end{theorem}

For example, the theorem applies to $1324657=132\oplus1\oplus213$.
Removing the central $1$ summand gives $132546=132\oplus213$,
the first open case highlighted by B\'ona \cite[Section~7]{B26}.
We give a sufficient condition for this case in terms of $132$-avoiding
transversals of Ferrers boards. The full conjecture remains open.

One reason to seek the inequality $a_n(p)\le i_{n+1}(p)$ is that
it controls the number of skew blocks in a uniform avoider.
Inserting a new maximum gives each parent a weight equal to its
number of legal insertion sites. This weight can be correlated with
the number of blocks. Marking blocks directly avoids the weighting
issue and yields a uniform exponential moment
(Corollary~\ref{cor:blocks}).

\paragraph{How the proofs fit together.}
Both arguments split a permutation plot into two parts and record
how their positions and values interleave. For a unique monotone
subsequence, each part admits a system of integer ranks. Counting
the admissible plots leads to a rational constant term in
Section~\ref{sec:unique-diagonal}. For $k\ge4$, algebraicity would
force fractional powers in the local expansion at the positive
singularity. Section~\ref{sec:unique-transcendence} rules out such
powers using the denominator of the constant term and reduction
modulo primes. Retaining the numerator yields the limiting ratio in
Sections~\ref{sec:ratios} and~\ref{sec:four}.
Appendix~\ref{app:fixed} extends the
constant-term and transcendence arguments to any fixed number of
occurrences. The advantage of treating one occurrence first is
the explicit numerator needed to find $c_k$.

For an internal singleton, the two interleavings
obey a ballot condition. A strict version of this condition forces
skew indecomposability. The proof of Theorem~\ref{th:singleton}
starts in Section~\ref{sec:ballot} and can be read independently.
Section~\ref{sec:laws} brings the arguments together. For increasing
patterns of length at least four, the limiting skew block count for
one occurrence has the same law as the limiting block count
for avoiders plus an independent increment, either zero or geometric.
In particular one occurrence increases the limiting mean number
of skew blocks.

\clearpage
\section{Exactly one monotone subsequence as a rational diagonal}
\label{sec:unique-diagonal}

Fix $k=h+1\ge 3$ and write $[n]=\{1,\ldots,n\}$. Complementing
the values gives the corresponding count for the decreasing pattern.
For an $h$-tuple $x=(x_1,\ldots,x_h)$ set
\[
 \Delta(x)=\prod_{1\le i<j\le h}(1-x_j/x_i),\qquad
 x^{-1}=(x_1^{-1},\ldots,x_h^{-1}).
\]
Using another $h$-tuple $y$, define for $0\le i\le k$
\[
 A_i=\sum_{a> i}x_a+\sum_{a<i}y_a,\qquad
 B_i=\sum_{a<i}x_a^{-1}+\sum_{a>i}y_a^{-1},
\]
where $1\le a\le h$ throughout. We write $\operatorname{CT}$ for
the constant term in the indicated variables, that is, the
coefficient in which each of their exponents is zero.

\begin{theorem}\label{thm:unique-diagonal}
For every $k\ge3$,
\begin{equation}\label{eq:unique-diagonal}
 \sum_{n\ge k} b_n(\iota_k)t^{2(n-k)}
 =
 \operatorname{CT}_{x,y}
 \frac{\Delta(x)\Delta(y^{-1})}
 {\displaystyle\prod_{i=0}^k\big[(1-tA_i)(1-tB_i)\big]} .
\end{equation}
The rational function is expanded first in $t$. In particular,
$B_{\iota_k}(z)$ is D-finite.
\end{theorem}

The role of the two sets of variables comes from the two parts of the
permutation plot on opposite sides of its unique increasing subsequence.
The following decomposition gives the precise restrictions on each part.

\subsection{The two parts of the plot}
Mark an increasing subsequence $c_1,\ldots,c_k$ in a permutation.
Adjoin two fictitious points $c_0$ and $c_{k+1}$ strictly southwest
and northeast, respectively, of the entire plot. For each unmarked point
$p$ put
\[
 I(p)=\#\{a\in[k]:c_a\text{ is left of }p\},\qquad
 J(p)=\#\{a\in[k]:c_a\text{ is below }p\}.
\]
An increasing chain is a nonempty sequence $p_1,\ldots,p_m$ of
unmarked points increasing in both coordinates. Write
\[
 u=\min\{I(p_1),J(p_1)\},\qquad
 v=\max\{I(p_m),J(p_m)\}.
\]
The marked subsequence is unique if and only if every such chain satisfies
\begin{equation}\label{eq:unique-any-chain}
 m\le v-u-1.
\end{equation}
To prove necessity, retain $c_1,\ldots,c_u$ before the chain and
$c_{v+1},\ldots,c_k$ after it. If $m\ge v-u$, this gives a sequence
of length at least $k$ from which one can select $k$ points including
an unmarked point. Conversely, split any second increasing subsequence
of length $k$ at its marked points, including the two fictitious
endpoints. Between consecutive retained points $c_a,c_b$ there are
$b-a-1$ omitted marks. The total number of unmarked points inserted
equals the total number of marks omitted. Some nonempty inserted
chain must therefore have length $m\ge b-a-1$. For that chain,
$u\ge a$ and $v\le b-1$, contrary to~\eqref{eq:unique-any-chain}.

We call the open interval between $c_i$ and $c_{i+1}$ in
position order \emph{position gap $i$}. Value gaps are defined
in the same way, using increasing value order. Thus $I,J$ are
the two gap indices.
Taking $m=1$ shows that every unmarked point lies in one of the parts
\[
 N=\{p:J(p)\ge I(p)+2\},\qquad
 S=\{p:I(p)\ge J(p)+2\}.
\]
For example, with just one unmarked point, any gap pair
$(I,J)$ with $|I-J|\ge2$ works. Hence
$b_{k+1}(\iota_k)=(k+1)^2-(k+1)-2k=k(k-1)$.

It suffices to check~\eqref{eq:unique-any-chain} separately in each
part. To see this, split a chain into maximal consecutive runs
in $N$ or $S$. At a transition from $N$ to $S$, the parameter $v$
of the preceding run is the final $J$ and the parameter $u$ of
the following run is the initial $J$, so $v\le u$ across the transition.
At a transition from $S$ to $N$ the same comparison uses $I$.
Summing the run inequalities gives~\eqref{eq:unique-any-chain}.

\subsection{Counting one part}
In $N$ the labels
\[
 L(p)=I(p)+1,\qquad R(p)=J(p)-1
\]
belong to $[h]$ and satisfy $L(p)\le R(p)$.  The lower labels $L$
are nondecreasing in position and the upper labels $R$ are nondecreasing
in value. Condition~\eqref{eq:unique-any-chain} is now
\begin{equation}\label{eq:unique-flag}
 m\le R(p_m)-L(p_1)+1
\end{equation}
for each increasing chain. A useful equivalent condition is the existence
of integers $d(p)\in[L(p),R(p)]$ that strictly increase along every
increasing chain. Such an assignment gives $m$ distinct integers
from $L(p_1)$ to $R(p_m)$, so \eqref{eq:unique-flag} follows.
Conversely, under \eqref{eq:unique-flag} take $d(p)$ to be the
maximum of $L(p_1)+m-1$ over all chains ending at $p$.
Appending a point to a chain increases this bound by one.

Figure~\ref{fig:unique} shows how these rank intervals certify
uniqueness. There can be several valid rank assignments for the same
plot. In the proof below, a greedy choice ensures that we count the
plot only once.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.38cm,y=.38cm]
\foreach \i in {1,...,11}{
 \draw[gray!18,line width=.27pt] (\i,.55)--(\i,11.45);
 \draw[gray!18,line width=.27pt] (.55,\i)--(11.45,\i);
 \node[font=\scriptsize] at (\i,0){\i};
 \node[font=\scriptsize] at (-.08,\i){\i};
}
\draw[navy!60,line width=1.1pt] (2,2)--(4,3)--(7,6)--(8,8)--(10,10);
\foreach \x/\y/\j in {2/2/1,4/3/2,7/6/3,8/8/4,10/10/5}{
 \fill[navy] (\x,\y) circle(2.6pt);
 \node[font=\scriptsize,anchor=south east,text=navy,inner sep=1.6pt] at (\x,\y){$c_{\j}$};
}
\foreach \x/\y/\j in {1/4/A,3/9/B,6/11/C}{
 \fill[sea] (\x,\y) circle(2.7pt);
 \node[font=\small,anchor=west,text=sea,inner sep=4pt] at (\x,\y){$\j$};
}
\foreach \x/\y/\j in {5/1/D,9/5/E,11/7/F}{
 \fill[rust] (\x,\y) circle(2.7pt);
 \node[font=\small,anchor=west,text=rust,inner sep=4pt] at (\x,\y){$\j$};
}
\node[anchor=west] at (14,6) {\begin{tabular}{@{}c@{\quad}c@{\quad}c@{\quad}c@{}}
\toprule
Point & $I$ & $J$ & Allowed ranks\\\midrule
$\color{sea}A$&0&2&$1$\\
$\color{sea}B$&1&4&$2,3$\\
$\color{sea}C$&2&5&$3,4$\\\midrule
$\color{rust}D$&2&0&$1$\\
$\color{rust}E$&4&2&$3$\\
$\color{rust}F$&5&3&$4$\\\bottomrule
\end{tabular}};
\end{tikzpicture}
\caption{The only increasing subsequence of length five in
$(4,2,9,3,1,11,6,8,5,10,7)$ is $2,3,6,8,10$.
The allowed ranks are the integers strictly between $I$ and $J$.
The upper part admits ranks $1,2,3$ and the lower part admits $1,3,4$.
Position gap 2 contains $D,C$ in that order. Value gap 2 contains
$A,E$ in order of increasing value.}\label{fig:unique}
\end{figure}

Given two vectors $\ell,r\in\mathbb Z_{\ge0}^h$ of equal total size,
assign lower labels in position order with multiplicities $\ell_i$
and upper labels in value order with multiplicities $r_j$. Let
$g_h(\ell,r)$ count the resulting permutations satisfying
\eqref{eq:unique-flag}, including the single-point inequalities.

\begin{lemma}\label{lem:unique-flag-ct}
We have
\[
 g_h(\ell,r)=
 \operatorname{CT}_x \Delta(x)
 \prod_{i=1}^h
 \left[\left(\sum_{a\ge i} x_a\right)^{\ell_i}
 \left(\sum_{a\le i} x_a^{-1}\right)^{r_i}\right].
\]
\end{lemma}

\begin{proof}
Choose real numbers $0=b_0<b_1<\cdots<b_h$. Realize the values of the
permutation by distinct real numbers $w\in(0,b_h)$, with upper label
$j$ on the interval $(b_{j-1},b_j)$. Endpoints and ties have measure zero.

Read the positions from right to left. At each step choose the largest
integer $d$ allowed by the upper label and strictly below the labels
already assigned to all larger values. Reject if $d$ is below the
current lower label. This greedy algorithm succeeds exactly when a
feasible assignment exists. By backward induction the greedy labels
are at least the corresponding labels of any feasible assignment.

Let $q_i$ be the maximum of $b_{i-1}$ and all previously read values
assigned integer $i$. Set $q_{h+1}=b_h$. Initially $q_i=b_{i-1}$.
The vector $q$ is nondecreasing, and a new value $w$ receives label $i$
precisely when $q_i<w<q_{i+1}$. Indeed $w>q_i$ permits label $i$
and precludes any larger value among the already assigned labels
$\le i$. If $w<q_{i+1}$, either its upper bound is at most $i$
or a previously read larger value has label $i+1$.
Replacing $q_i$ by $w$ preserves monotonicity. A value $w<q_1$
is rejected since no positive label is available.

For a lower label $j$, the operator that integrates over all successful
choices is therefore
\[
 (T_j f)(q)=\sum_{i=j}^h\int_{q_i}^{q_{i+1}}
 f(q_1,\ldots,q_{i-1},w,q_{i+1},\ldots,q_h)\,dw .
\]
The volume of accepted words is
$(T_h^{\ell_h}\cdots T_1^{\ell_1}1)(b_0,\ldots,b_{h-1})$.
The rightmost position of the permutation is read first, so its
integration is outermost. In evaluating the composition we start
instead with $T_1$, acting on the constant function $1$.

For a polynomial $P$ put
\[
 H(P)(q)=\operatorname{CT}_x\Delta(x)P(x)
 \exp\left(\sum_{i=1}^h\frac{b_h-q_i}{x_i}\right).
\]
Only finitely many terms of the exponential contribute to this
constant term. Since $\Delta$ has total degree zero and constant term
one, $H(1)=1$. If $P$ is symmetric in $x_j,\ldots,x_h$, then
\begin{equation}\label{eq:unique-volterra}
 T_jH(P)=H\left(P\sum_{i=j}^h x_i\right).
\end{equation}
Indeed, integration in coordinate $i$ gives $x_i$ times the difference
of the exponentials at $q_i$ and $q_{i+1}$. For $i<h$, the exponential
at the upper endpoint is symmetric in $x_i,x_{i+1}$, whereas
$x_i\Delta(x)$ is antisymmetric in those variables. Its constant term
after multiplication by $P$ and that exponential vanishes.
For $i=h$ the upper endpoint gives an exponential independent of $x_h$,
and $x_h\Delta(x)P(x)$ has strictly positive powers of $x_h$.
Only the lower endpoints survive.

The polynomial built in the first $j-1$ groups is symmetric in
$x_j,\ldots,x_h$, so repeated use of~\eqref{eq:unique-volterra} gives
the volume as
\[
 \operatorname{CT}_x \Delta(x)
 \prod_{i=1}^h\left(\sum_{a\ge i}x_a\right)^{\ell_i}
 \exp\left(\sum_{j=1}^h(b_j-b_{j-1})\sum_{a\le j}x_a^{-1}\right).
\]
A permutation with multiplicities $r$ contributes volume
\[
 \prod_{j=1}^h\frac{(b_j-b_{j-1})^{r_j}}{r_j!},
\]
since the $r_j$ values in interval $j$ have a prescribed order.
Comparing coefficients in the interval lengths proves the lemma.
\end{proof}

\subsection{Interleaving the two parts}
\begin{proof}[Proof of Theorem~\ref{thm:unique-diagonal}]
Use Lemma~\ref{lem:unique-flag-ct} with $x$ for $N$.
Transposing the plot of $S$ exchanges $I$ and $J$, so the lemma
applies to the transposed part with variables $y^{-1}$.
In position gap $i$, a point of $N$ contributes
$\sum_{a>i}x_a$ and a point of $S$ contributes
$\sum_{a<i}y_a$. Interleaving the two position lists while preserving
their internal orders gives the ordinary binomial expansion of
$A_i^m$ for a gap of size $m$. In value gap $i$ the corresponding
contributions are $\sum_{a<i}x_a^{-1}$ and
$\sum_{a>i}y_a^{-1}$, giving $B_i^m$. The position and value
interleavings are independent since the two separate chain conditions
suffice for uniqueness. Each pair of interleavings determines exactly
one permutation once the two permutations inside the parts are chosen.

Summing over the gap sizes gives the geometric factors
in~\eqref{eq:unique-diagonal}. The constant term enforces equality of
the position and value totals within each part. Every unmarked point
thus contributes $t^2$. The marked increasing subsequence is unique,
so forgetting its marks introduces no multiplicity.

The \emph{diagonal} of a series in $t,X_1,\ldots,X_b$ keeps just
the terms in which all exponents agree and replaces
$t^m X_1^m\cdots X_b^m$ by $t^m$.
Let $F(t,X)$ be the rational function in \eqref{eq:unique-diagonal}
before constant-term extraction, with $X=(x,y)$ and $b=2h$.
Put $M=X_1\cdots X_b$. Then
\[
           Q(t,X)=t^h M^h F(tM,X)
\]
is regular at the origin. The substitution clears negative powers
in the denominator and $M^h$ clears those in the numerator.
By construction, the diagonal of $Q$ is $t^h\operatorname{CT}_X F(t,X)$.
Lipshitz's theorem \cite{Lipshitz} makes this diagonal D-finite.
Multiplying by $t^{-h}$, substituting $t=\sqrt z$, and multiplying
by $z^k$ preserve D-finiteness and give $B_{\iota_k}(z)$.
\end{proof}

\subsection{The two factors for \texorpdfstring{$123$}{123}}\label{sec:123}

At $k=3$ the parts never share a gap. In position order $N$
uses gaps $0,1$ and $S$ uses $2,3$. In value order their roles
are reversed. Hence we can count the two parts independently.
For $|N|=m$ its contribution to \eqref{eq:unique-diagonal},
apart from $t^{2m}$, is
\[
 D_m=\operatorname{CT}_x(1-x_2/x_1)
                U_m(x_1,x_2)U_m(x_2^{-1},x_1^{-1}),
 \qquad
 U_m(a,b)=\sum_{j=0}^m (a+b)^{m-j} b^j .
\]
Here $j$ counts the points in position gap $1$ in the first
factor, or in value gap $2$ in the second. The coefficient of
$a^i b^{m-i}$ in $U_m$ is $\binom{m+1}{i+1}$, since
$aU_m=(a+b)^{m+1}-b^{m+1}$. Thus the constant term without the
factor $1-x_2/x_1$ is a convolution of two binomial rows. Including
the factor subtracts the adjacent convolution. Indeed, the two
indices of the coefficients in $U_m$ sum to $m$ in the first
term and to $m+1$ in the subtracted term. We get
\[
 D_m=\binom{2m+2}m-\binom{2m+2}{m-1}
    =\frac{3}{m+3}\binom{2m+2}m=[z^m]C(z)^3
\]
by Lagrange inversion for $C=1+zC^2$. We use the convention
$\binom{n}{j}=0$ outside $0\le j\le n$. The other part gives
the same numbers by transposition, recovering Noonan's formula
$B_{123}(z)=z^3 C(z)^6$. Starting with $k=4$, both parts can
occupy gap $2$, and the product no longer separates.

\section{A criterion for transcendence using sections modulo primes}
\label{sec:unique-transcendence}

We first use \eqref{eq:unique-diagonal} to address the parity
problem from the introduction. Discarding all cancellations in
the numerator still leaves an upper bound that stays finite at
the positive singularity for $h\ge4$ and grows at most as the
square of a logarithm for $h=3$. The criterion below explains why
this weak information about the denominator suffices.

\begin{theorem}\label{thm:ct-majorant}
Let $G(t)\in\mathbb Z[[t]]$ have finite positive radius of convergence
$\rho$ and a singularity at $t=\rho$. Suppose that
\[
 G(t)=\operatorname{CT}_X\frac{N(t,X)}{D(t,X)},\qquad D(0,X)=1,
\]
where $N,D$ are polynomials in $t$ with integer Laurent polynomial
coefficients in a finite list $X$ of variables. If for every Laurent
monomial $X^a$ the series
\[
 \operatorname{CT}_X\frac{X^a}{D(t,X)}
\]
converges absolutely for $|t|<\rho$ and is
$O((1-t/\rho)^{-\epsilon})$ as $t\uparrow\rho$ for every
$\epsilon>0$, then $G$ is transcendental over $\mathbb Q(t)$.
\end{theorem}

The idea is to study coefficients in arithmetic progressions
whose common difference is a prime $p$. For $0\le r<p$, the
\emph{section operator} $\Lambda_r$ retains the coefficients at
indices congruent to $r$ and closes up the gaps,
\[
 \Lambda_r\left(\sum_n c_n t^n\right)=\sum_m c_{pm+r}t^m .
\]
This operation is useful in the study of Christol's theorem
\cite{ABC}. Over the field $\mathbb F_p$ with $p$ elements, mixed
terms in the binomial expansion of a $p$th power vanish, and
$c^p=c$ for every coefficient $c$. Thus $f(t)^p=f(t^p)$, and
every series over $\mathbb F_p$ satisfies
\begin{equation}\label{eq:reconstruct}
                  f(t)=\sum_{r=0}^{p-1} t^r(\Lambda_r f)^p.
\end{equation}
For example, take the first five terms of the Catalan series,
$f=1+t+2t^2+5t^3+14t^4$. Modulo $3$ we have $\Lambda_1 f=1+2t$.
The term $t(1+2t)^3=t+2t^4$ restores exactly the terms of
degrees $1$ and $4$.

To see the obstruction at a fractional power, suppose $G(\rho-s^2)$ has a nonzero $s^3$ term.
If for large $p$ we can write, after reduction,
\[
       G(\rho-s^2)=\sum_{r=0}^{p-1}(\rho-s^2)^r H_r(s)^p
\]
with each $H_r$ a power series in $s$, the right side has only
even powers below degree $p$. This contradicts the $s^3$ term.
The difficulty is that \eqref{eq:reconstruct} is a formula at
$t=0$. We need an identity valid at the singular point, with
no negative powers in the series $H_r$.

\begin{proof}
Suppose that $G$ is algebraic. We give two descriptions of its
sections, one from the constant term and one from an algebraic
equation. Comparing them will give the required regularity.

\smallskip\noindent
\emph{The denominator gives a finite list of shifts.}
Reduction modulo $p$ gives $N/D=ND^{p-1}/D(t^p,X^p)$.
Every exponent in the new denominator is divisible by $p$.
In the numerator
$ND^{p-1}$, retain the terms $t^{pm+r}X^{pa}$ and replace them by
$t^m X^a$ with unchanged coefficients. Denote the resulting polynomial
by $M_r$. Then
\[
 \Lambda_r G=\operatorname{CT}_X \frac{M_r}{D}\pmod p.
\]
The exponents in $M_r$ are bounded independently of $p$ and $r$,
since the exponents in $ND^{p-1}$ are bounded by a fixed constant
times $p$. Thus every $\Lambda_r G$ belongs modulo $p$ to the span
of a fixed finite list $W_1,\ldots,W_b$ of series of the form
$\operatorname{CT}_X (t^m X^a/D)$. Each $W_j$ grows more slowly than any
positive power of $(\rho-t)^{-1}$ by hypothesis.

\smallskip\noindent
\emph{The algebraic equation gives an identity on every branch.}
Take an irreducible equation $P(t,G)=0$ with $P\in\mathbb Z[t,Y]$,
and set $H=P_Y(t,G)$, where the subscript denotes partial
differentiation. Irreducibility in characteristic zero gives
$H\ne0$. All sufficiently large primes preserve the first nonzero
coefficient of $H$. For such a prime define $Q_0,\ldots,Q_{p-1}$
over $\mathbb F_p$ by
\[
 [t^aY^b]Q_r(t,Y)
 =[t^{pa+r}Y^{pb+p-1}]\,YP_Y(t,Y)P(t,Y)^{p-1}.
\]
These polynomials have degrees at most $\deg_t P$ and $\deg_Y P$
in the respective variables. The same $Q_r$ work on every branch
$Y=F$ of $P(t,Y)=0$ in characteristic $p$ with $P_Y(t,F)\ne0$.
More precisely,
\begin{equation}\label{eq:unique-cartier}
 F=\sum_{r=0}^{p-1}t^r
 \left(\frac{Q_r(t,F)}{P_Y(t,F)}\right)^p .
\end{equation}
To verify this identity, take the coefficient of $u^{p-1}$ in
\[
 (F+u)P_Y(t,F+u)P(t,F+u)^{p-1}.
\]
It is $F P_Y(t,F)^p$. On the other hand, expanding
$YP_Y(t,Y)P(t,Y)^{p-1}$ first, only powers $Y^{pb+p-1}$ contribute,
each giving $F^{pb}$. Indeed, for $0\le c<p$ we have
$(F+u)^{pb+c}=(F^p+u^p)^b(F+u)^c$, so the coefficient of
$u^{p-1}$ vanishes unless $c=p-1$.
Collecting powers of $t$ according to their residues gives
$\sum_r t^rQ_r(t,F)^p$, as claimed.

At the expansion $F=G\bmod p$ at zero, the quotients in
\eqref{eq:unique-cartier} are Laurent series. Comparing exponents
in each residue class as in \eqref{eq:reconstruct} gives
\[
 \Lambda_r G=Q_r(t,G)/H\pmod p .
\]

\smallskip\noindent
\emph{Comparing the two descriptions in characteristic zero.}
We want the slow growth of the shifts to pass to the quotients
in \eqref{eq:unique-cartier}. Although the quotients depend on
$p$, a single linear system will suffice.
Let $\mathcal B$ be the space of polynomials over $\mathbb Q$ within
the preceding degree bounds. Consider the linear equations on
$(Q,c_1,\ldots,c_b)\in\mathcal B\times\mathbb Q^b$ expressing
\[
 Q(t,G)-H\sum_{j=1}^b c_j W_j=0
\]
coefficient by coefficient at zero. This integer matrix has only
finitely many columns. Choose a nonzero minor of size equal to its
rank over $\mathbb Q$, with the empty minor allowed. All larger minors
vanish identically. Thus outside finitely many primes the rank is
unchanged, and a fixed rational basis of the kernel reduces to a basis
of the kernel modulo $p$ (clear denominators and exclude the finitely
many primes that destroy independence). The two descriptions of $\Lambda_r G$ show that $Q_r$ is the
first coordinate of a solution modulo $p$. Thus, as a polynomial,
$Q_r$ is a linear combination modulo $p$ of the first coordinates
$Q^{(j)}$ of this fixed basis. In characteristic zero every
$Q^{(j)}(t,G)/H$ grows more slowly
than any positive power of $(\rho-t)^{-1}$ along the real radius.
It agrees with a linear combination of the $W_i$, since the identity
after multiplication by $H$ holds throughout $|t|<\rho$.
Possible zeros of $H$ there are removable for the quotient.

\smallskip\noindent
\emph{At the singular point.}
By the Newton--Puiseux theorem, a local branch of an algebraic
function admits a convergent series in fractional powers of
$\rho-t$, with only finitely many negative exponents.
Our constant-term representation gives the same slow growth
bound for $G$ as for the shifts, excluding negative exponents.
Thus the branch reached from the left has an expansion
\[
 t=\rho-s^e,\qquad F(s)=G(\rho-s^e)=\sum_{j\ge0}f_j s^j ,
\]
where $e\ge1$. Here $\rho$ is algebraic, since it is a zero of
the leading coefficient or the discriminant of $P$ in $Y$.
Newton--Puiseux then gives algebraic coefficients $f_j$.
If all nonzero terms had degrees divisible by $e$, this would be
a convergent power series in $\rho-t$, contradicting singularity.
Fix $a$ with $e\nmid a$ and $f_a\ne0$. Each
\[
 \frac{Q^{(j)}(\rho-s^e,F(s))}{P_Y(\rho-s^e,F(s))}
\]
has no negative powers of $s$, since it is a Laurent series with
growth slower than every positive power of $1/s$ as $s\downarrow0$.

\smallskip\noindent
\emph{Reducing all coefficients at once.}
A finite list of algebraic numbers can be reduced simultaneously
in a finite extension of $\mathbb F_p$ for all large primes $p$.
Indeed, write them as rational polynomials in one algebraic
integer generating their number field. Exclude primes dividing
the denominators and send the generator to a root of its reduced
minimal polynomial. To keep a particular nonzero number nonzero,
include its inverse in the list.

Our series have infinitely many coefficients. To see why a
finite list suffices, let $d$ be the vanishing order of
$P_Y(\rho-s^e,F(s))$ at $s=0$. Choose $m>d$ and put
$B(s)=\sum_{j<m} f_j s^j$. The polynomial
\[
 s^{-m-d}P(\rho-s^e,B(s)+s^m V)
\]
has no negative powers of $s$ because the coefficient of $V$ before division
has order $m+d$, higher powers have order at least $2m$, and the
constant term must be divisible by $s^{m+d}$ because $V=(F-B)/s^m$
is a power-series solution. At $s=0$ the equation is linear with
nonzero slope. Successive coefficient comparison therefore constructs
the entire series from $\rho$, the coefficients of $B$ and the
inverse slope, using only additions and multiplications. Including
the inverse of the leading coefficient of $P_Y(\rho-s^e,F(s))$
likewise suffices for the displayed quotients, after excluding
denominators in the $Q^{(j)}$. We also preserve $f_a\ne0$ on
reduction.

This is where the fixed basis matters. The $Q_r$ vary with $p$,
but the quotients for the basis polynomials are a fixed finite
list of regular series that we can reduce simultaneously.

Now choose a sufficiently large $p>a$. Apply~\eqref{eq:unique-cartier}
to the reduction of $F(s)$, with $t=\rho-s^e$. Each $Q_r$ is a
linear combination of the reduced $Q^{(j)}$, so each quotient in
parentheses is regular in $s$. Its $p$th power
has only exponents divisible by $p$. Hence below degree $p$ the
right-hand side has only powers of $s$ divisible by $e$. Its coefficient
at $s^a$ is zero, contradicting $f_a\ne0$. This proves the theorem.
\end{proof}

\subsection{Application to exactly one monotone subsequence}

\begin{theorem}\label{thm:unique-transcendence}
For every $k\ge4$, the ordinary generating function for permutations
containing exactly one increasing subsequence of length $k$ is
transcendental. The same holds for decreasing subsequences.
\end{theorem}

\begin{proof}
Let $h=k-1\ge3$ and let $G(t)$ be the left-hand side
of~\eqref{eq:unique-diagonal}. We verify the majorant hypothesis at
$\rho=1/h$. All factors in the reciprocal denominator in that formula
have nonnegative coefficients. For each interior index $1\le i\le h$,
both $A_i$ and $B_i$ have exactly $h-1$ terms. Consequently the sum
of all weights of the interior factors at $t=1/h$, ignoring all
constant-term constraints, is
\[
 \left(1-\frac{h-1}{h}\right)^{-2h}=h^{2h}.
\]

Fix any monomial from these interior factors and multiply it by
the arbitrary Laurent monomial in Theorem~\ref{thm:ct-majorant}.
There remain four endpoint factors. Two involve $x$ only and two
involve $y$ only, with identical form for the two sets of variables.
For $0<t<1/h$ and any $b\in\mathbb Z^h$ consider
\[
 \operatorname{CT}_x x^b
   \sum_{m,l\ge0}(ht)^{m+l}
   \left(\frac{x_1+\cdots+x_h}{h}\right)^m
   \left(\frac{x_1^{-1}+\cdots+x_h^{-1}}{h}\right)^l .
\]
For each $m$ the total degree forces $l=m+\sum_i b_i$, so there is
at most one admissible $l$. The coefficients in each normalized
power sum to one. The largest coefficient in the first power
is at most $C(h)(m+1)^{-(h-1)/2}$ by Stirling's formula, since
the maximum multinomial coefficient is attained when the parts
differ by at most one. The constant term of the product is at
most this maximum times the sum of coefficients in the second
power. Using $(ht)^{m+l}\le(ht)^m$ gives the uniform bound
\begin{equation}\label{eq:logpair}
 C(h)\sum_{m\ge0}\frac{(ht)^m}{(m+1)^{(h-1)/2}}
 =
 \begin{cases}
  O(1+\log(1/(1-ht))) & h=3,\\
  O(1) & h\ge4.
 \end{cases}
\end{equation}
The same bound holds with the second factor omitted by keeping
only $l=0$. We will use this observation in Appendix~\ref{app:fixed}.
Apply the estimate to $x$ and $y$ separately and sum the
interior weights. This proves absolute convergence inside the disk
and at worst squared logarithmic growth along the radius for every
Laurent shift. For instance, at the first new odd length $k=5$
the exponent $(h-1)/2=3/2$ in \eqref{eq:logpair} already gives
a convergent majorant at $t=1/4$. We need no information about
the leading constant in \eqref{eq:regev}.

For the reverse radius bound, take the skew sum of the increasing
permutation of length $k$ with any permutation avoiding that pattern.
This yields exactly one copy because an increasing subsequence cannot
use both summands. By Regev's asymptotic formula, the avoiders of
length $n$ have exponential growth $h^{2n}$ up to a polynomial factor.
Thus $G$ has radius exactly $1/h$. Its coefficients are nonnegative,
so the positive point $1/h$ is singular by Pringsheim's theorem.
Theorem~\ref{thm:ct-majorant} proves transcendence of $G$. For a series with
rational coefficients, algebraicity over $\mathbb C(z)$ implies
algebraicity over $\mathbb Q(z)$, since the coefficients of a
polynomial relation of fixed bidegree solve a rational homogeneous
linear system with finitely many unknowns. Thus if
$B_{\iota_k}(z)$ were algebraic, substitution $z=t^2$ and
division by $t^{2k}$ would make $G$ algebraic. Complementation
gives the decreasing case.
\end{proof}

For $k=3$ we have $h=2$ and a single unshifted pair of endpoint
factors already contributes
$\sum_m\binom{2m}{m}t^{2m}=(1-4t^2)^{-1/2}$ by the binomial theorem.
The growth hypothesis fails, as it must for the algebraic series
$z^3 C(z)^6$ of the introduction.

With several marked chains a rank may become available in one
position gap and cease to be available in another.
Appendix~\ref{app:fixed} tracks the distribution of their current
value thresholds from one gap to the next, then applies the same
criterion to prove Theorem~\ref{th:fixed}.

\section{Why the ratio has a limit}\label{sec:ratios}

For transcendence we could ignore the cancellations in the
numerator of \eqref{eq:unique-diagonal}. To find a leading constant
we need the two Vandermonde factors. The point is that once
the interior gaps are fixed, the end gaps of each part give an
avoidance number with a shift. We first determine the cost of a
fixed shift, then show that the sum of all the resulting terms
can be controlled uniformly.

The proof also gives a probabilistic conclusion. In a uniform
permutation with exactly one increasing subsequence of length
$k$, the size of the smaller of the two parts $N,S$ stays bounded
in probability as $n$ tends to infinity.
Throughout this section $h=k-1\ge2$, $\gamma=(h^2-1)/2$ and
$a_n=a_n(\iota_k)$.

\subsection{The four end gaps}
In \eqref{eq:unique-diagonal} each of the $2h$ factors from
interior gaps involves $h-1$ letters, while those from the two
end gaps in each order involve $h$. Writing
$X=\sum_i x_i$ and $\bar X=\sum_i x_i^{-1}$, the end gaps give
the factors $(1-tX)^{-1}$ and $(1-t\bar X)^{-1}$ for $N$, and the
same pair in $y$ for $S$. We need the following estimate when
a monomial from the interior gaps multiplies the end factors.

For $\nu\in\mathbb Z^h$ set $w=\sum_i\nu_i$, $D=\binom h2$ and
\[
 d(\nu)=\prod_{1\le i<j\le h}\frac{\nu_j-\nu_i+j-i}{j-i},
 \qquad
 T_\nu(u)=\operatorname{CT}_x\Delta(x)x^\nu X^u\bar X^{u+w}.
\]
Set $T_\nu(u)=0$ if $u$ or $u+w$ is negative. By total degree, every
other choice for the second exponent in $T_\nu(u)$ would give zero.
When $\nu=0$, Lemma~\ref{lem:unique-flag-ct} with every lower
label $1$ and every upper label $h$ gives $T_0(u)=a_u$. Indeed,
the only restriction is avoidance of a chain of length $h+1$.
What changes when the interior gaps supply a monomial $x^\nu$?

\begin{lemma}\label{lem:shift}
For each fixed $\nu$,
\begin{equation}\label{eq:ratio-shift}
 \lim_{u\to\infty}\frac{T_\nu(u)}{a_u}=h^w d(\nu).
\end{equation}
Uniformly in $\nu$ and in $u$ with $u\ge0$ and $u+w\ge0$, we have
\begin{equation}\label{eq:ratio-bound}
 |T_\nu(u)|\le C(1+\|\nu\|_1)^D h^{2u+w}
                    (1+\min(u,u+w))^{-\gamma},
\end{equation}
where $\|\nu\|_1=\sum_i|\nu_i|$ and $C$ depends only on $h$.
\end{lemma}

\begin{proof}
Integrate on $|x_1|=\cdots=|x_h|=1$ with normalized angular
measure, so that $\bar X$ is the complex conjugate of $X$ and
integration extracts the constant term. Since $X,\bar X$ are
symmetric, we may average $\Delta(x)x^\nu$ over permutations of
the variables. Expanding one Vandermonde determinant gives this
average as
\begin{equation}\label{eq:alt}
 \frac{\left|\prod_{i<j}(x_i-x_j)\right|^2}{h!}\,S_\nu(x),
 \qquad
 S_\nu(x)=\frac{\det[x_j^{\nu_i+i-1}]_{i,j=1}^h}
                  {\det[x_j^{i-1}]_{i,j=1}^h}.
\end{equation}
Indeed, write $\Delta(x)=\prod_{i<j}(x_i-x_j)/\prod_i x_i^{h-i}$
in the average. The numerator alternates, so the remaining sum
is a determinant, and on the torus $\overline{x_i}=x_i^{-1}$.
The factor multiplying $S_\nu$ in \eqref{eq:alt} is nonnegative.

We need a uniform bound for the quotient and its value on
the diagonal. Shift the exponents $\nu_i+i-1$ by a common
integer $b$ so that their minimum is zero. This multiplies the
numerator by $(x_1\cdots x_h)^b$. Both the absolute value on
the torus and the value at $(1,\ldots,1)$ are unchanged. Write $e_i$ for
the resulting nonnegative exponents. Use divided differences, defined by $f[x]=f(x)$ and
\[
 f[x_1,\ldots,x_j]=
 \frac{f[x_2,\ldots,x_j]-f[x_1,\ldots,x_{j-1}]}{x_j-x_1}.
\]
Initially take distinct arguments. In both determinants replace
column $j$ of values by divided differences at $x_1,\ldots,x_j$.
These are identical triangular column operations, so the ratio
is unchanged. For the monomial of degree $e$ the new entry in
column $j$ is
\[
 [z^{e-j+1}]\prod_{a=1}^j(1-x_a z)^{-1},
\]
as follows by applying the recursion for divided differences to
$(1-xz)^{-1}$. In the denominator this gives a triangular matrix
with diagonal entries one. Thus the quotient extends to equal
arguments, and the absolute value of each new numerator entry is
at most $\binom{e_i}{j-1}$, with equality at all ones. It follows that
\[
 |S_\nu(x)|\le C'(1+\|\nu\|_1)^D,\qquad
 S_\nu(1,\ldots,1)=\det\!\left[\binom{e_i}{j-1}\right]=d(\nu).
\]
The last equality is the Vandermonde determinant in the $e_i$
divided by $\prod_{j=1}^h(j-1)!$.

Since $T_0(u)=a_u$, the squared Vandermonde in \eqref{eq:alt}, divided by $h!$
and multiplied by $|X|^{2u}/a_u$, gives a probability density.
As $u\to\infty$ its mass concentrates near the diagonal
$x_1=\cdots=x_h$. Outside any neighborhood of that set we have $|X|\le h-\epsilon$ for some $\epsilon>0$, whereas
$a_u\sim C_h h^{2u}u^{-\gamma}$ by \eqref{eq:regev}.

For $w\ge0$, $T_\nu(u)/a_u$ is the mean of $S_\nu(x)\bar X^w$
under this density. The latter function is constant $h^w d(\nu)$
on the diagonal by homogeneity. For $w<0$ use the density with
$u+w$ in place of $u$ and the function $S_\nu(x)X^{-w}$, and
multiply by $a_{u+w}/a_u\to h^{2w}$. This proves
\eqref{eq:ratio-shift}. Bounding the same functions on the
full torus and using $a_j\le C''h^{2j}(1+j)^{-\gamma}$ proves
\eqref{eq:ratio-bound}.
\end{proof}

\subsection{A summable bound for the smaller part}

For a permutation with a unique occurrence, let
$m=\min(|N|,|S|)$ and $M=\max(|N|,|S|)$, so $n=k+m+M$.
Let $c_{n,m}$ be the count with this minimum $m$, divided by $a_n$,
and set it to zero for impossible sizes.

\begin{proposition}\label{prop:ratio}
For each $m\ge0$, the limit $C_m^{(k)}=\lim_{n\to\infty} c_{n,m}$
exists. Uniformly in $n,m$ we have $0\le c_{n,m}\le C(1+m)^{-\gamma}$.
Consequently
\begin{equation}\label{eq:limit}
 \lim_{n\to\infty}\frac{b_n(\iota_k)}{a_n(\iota_k)}
   =c_k=\sum_{m\ge0}C_m^{(k)}>0 .
\end{equation}
\end{proposition}
\begin{proof}
By transposition it suffices to take $|N|=M$, $|S|=m$ and
double the result unless $m=M$. Expand the $2h$ interior
geometric series in \eqref{eq:unique-diagonal}. Fix one term
before collecting like monomials. If it uses $R$ positions and $T$
values of $N$, its monomial $x^\nu$ has $w=R-T$, so the two
end factors for $N$ must supply exactly
$X^{M-R}\bar X^{M-T}$. The resulting contribution in $x$ is
$T_\nu(M-R)$. For $S$ the same description holds after replacing
$y$ by its inverse and exchanging positions with values.

For fixed $m$ and a fixed interior term, the $S$ part is independent
of $n$ once the term is possible. By \eqref{eq:ratio-shift} and
\eqref{eq:regev},
\begin{equation}\label{eq:interior-weight}
 \frac{T_\nu(M-R)}{a_n}\longrightarrow
             h^{-2k-2m-R-T}d(\nu).
\end{equation}
We justify passing to the limit in the entire sum. Let $\ell$ be
the total length of the chosen term, counting both orders and both
parts. For a part of size $s$ with feasible interior counts $R',T'$,
both $\|\nu'\|_1$ and $\max(R',T')$ are at most $\ell$. Since
$(1+s)/(1+s-\max(R',T'))\le1+\ell$, \eqref{eq:ratio-bound} bounds
its contribution by
$C(1+\ell)^{D+\gamma}h^{2s-R'-T'}(1+s)^{-\gamma}$.
Multiplying the two bounds and dividing by $a_n$ gives at most
\[
 C'(1+\ell)^{2D+2\gamma}h^{-\ell}(1+m)^{-\gamma}
\]
because $(1+n)/(1+M)$ stays bounded.
There are exactly $\binom{\ell+2h-1}{2h-1}(h-1)^\ell$ interior
terms of length $\ell$ with multiplicities. The exponential
factor $((h-1)/h)^\ell$ makes the sum over $\ell$ converge, and
$\gamma>1$ makes the sum over $m$ converge as well.
Dominated convergence proves \eqref{eq:limit}. Positivity also
follows directly by taking the skew sum of $\iota_k$ and a
length-$(n-k)$ avoider, giving $b_n(\iota_k)\ge a_{n-k}(\iota_k)$.
\end{proof}

For a uniform permutation counted by $b_n(\iota_k)$ we have
\[
 \Pr\bigl(\min(|N|,|S|)=m\bigr)
       =\frac{c_{n,m}}{b_n(\iota_k)/a_n}
       \longrightarrow \frac{C_m^{(k)}}{c_k}.
\]
The limiting probabilities sum to one. Thus with probability at least
$1-\epsilon$ the smaller part has size bounded independently of $n$.
For $k=4$ the tail after $m$ terms is $O((m+1)^{-3})$. Any partial
sum gives a lower bound on $c_4$ without the implied constant.

For a check at $k=3$, Section~\ref{sec:123} gives
$c_{n,m}=2D_m D_{n-3-m}/a_n$ for $n>2m+3$. Here $D_n/a_n\to12$
by the binomial formula, so $C_m^{(3)}=3D_m/(8\cdot4^m)$.
Their sum is $3C(1/4)^3/8=3$, as in the introduction.

\section{The conjectured value for \texorpdfstring{$1234$}{1234}}\label{sec:four}

Take $h=3$ and abbreviate $C_m^{(4)}$ to $C_m$. There are two ways
to use \eqref{eq:limit}. The first $37$ terms already suffice to
disprove the conjecture $c_4=1/2$. Evaluating the full sum gives
\eqref{eq:c4}. Both calculations start from the same rational
function.

\subsection{Fixing the size of the smaller part}

Use independent triples $y=(y_1,y_2,y_3)$ and $v=(v_1,v_2,v_3)$ for
the positions and values of $S$. We will substitute
$v=(y_3^{-1},y_2^{-1},y_1^{-1})$ after extracting the terms of
degree $m$ in each triple. Denote this extraction by $[m,m]$.
The reversal of the indices makes the formulas for positions and
values symmetric. We will need $P(u,v)=\sum_{i,j=0}^2 p_{ij}u^iv^j$
and the rational function $L$ given by
\[
 L(y)=\frac{1}{(2-y_1)^3(3-y_1-y_2)(3-y_1-y_2-y_3)},\qquad
 [p_{ij}]_{i,j=0}^2=
 \begin{pmatrix}
 280&-231&48\\
 -231&189&-39\\
 48&-39&8
 \end{pmatrix}.
\]

\begin{lemma}\label{lem:contrib}
For every $m\ge0$,
\begin{equation}\label{eq:ratio-contribution}
 C_m=2\operatorname{CT}_y \Delta(y^{-1})
 \left.\big\{[m,m]P(y_1,v_1)L(y)L(v)\big\}
 \right|_{v=(y_3^{-1},y_2^{-1},y_1^{-1})}.
\end{equation}
\end{lemma}
\begin{proof}
Let $\theta_i=x_i\partial/\partial x_i$ and put
$\mathcal D=\prod_{i<j}\frac{\theta_j-\theta_i+j-i}{j-i}$.
On $x^\nu$ the operator $\mathcal D$ acts by multiplication
by $d(\nu)$ in \eqref{eq:interior-weight}. The product of the
six interior gap series at $t=1/3$ is
\[
 H(x;y,v)=\prod_{i=1}^3
 \left(1-\frac{\sum_{a>i}x_a+\sum_{a<i}y_a}{3}\right)^{-1}
 \left(1-\frac{\sum_{a<i}x_a^{-1}+\sum_{a>i}v_{4-a}}{3}\right)^{-1}.
\]
By \eqref{eq:interior-weight}, the function to which $[m,m]$
must be applied, before doubling, is
\begin{equation}\label{eq:deriv}
 \frac{(\mathcal D H)(1,1,1;y,v)}
 {3^8(1-\sum_i y_i/3)(1-\sum_i v_i/3)} .
\end{equation}
Each of the $m$ positions and $m$ values in $S$ contributes $1/3$,
whether from an interior or an end gap.
The choices for $N$ in interior gaps account for $3^{-R-T}$,
and the four marked points account for $3^{-8}$. Evaluating
the derivatives at $x_i=1$ sums the powers of the $x_i$ with
weight $d(\nu)$. The interior series converge on a neighborhood
of $x_i=1$ when the $y_i,v_i$ are small.

To verify the differentiation set $F(a,b;p)=1/[(3-a-p)(3-a-b)]$.
Then
\[
 H=\frac{3^6 F(x_1^{-1},x_2^{-1};v_1)F(x_3,x_2;y_1)}
               {(3-v_1-v_2)(3-y_1-y_2)} .
\]
Write $A,B$ for $a\partial_a,b\partial_b$ on the first $F$
and $C,D$ for the same operators on the second $F$. Thus
$\theta_1,\theta_2,\theta_3$ become $-A,D-B,C$, respectively.
With $Z=2-p$ the required derivatives are
\[
\begin{array}{c@{\qquad}l@{\qquad}c@{\qquad}l}
\toprule
 (i,j)&Z^3(A^iB^jF)(1,1;p)&(i,j)&Z^3(A^iB^jF)(1,1;p)\\
\midrule
 (0,0)&Z^2 &(1,1)&2Z^2+Z\\
 (1,0)&Z^2+Z &(0,2)&3Z^2\\
 (0,1)&Z^2 &(2,1)&8Z^2+5Z+2\\
 (2,0)&3Z^2+3Z+2 &(1,2)&8Z^2+3Z\\
\bottomrule
\end{array}
\]
Applying $(1+D-B+A)(2+C+A)(1+C+B-D)/2$ to the product of the
two $F$'s therefore gives, with $Z=2-v_1$ and $W=2-y_1$,
\[
 \frac{Z+W+2(Z^2+W^2)+5ZW+7ZW(Z+W)+8Z^2W^2}{Z^3W^3}
 =\frac{P(y_1,v_1)}{Z^3W^3}.
\]
Substitution in \eqref{eq:deriv} gives $P(y_1,v_1)L(y)L(v)$.
The constant term in $y$ and the factor of two for transposition
now give \eqref{eq:ratio-contribution}.
\end{proof}

\subsection{A finite disproof of the conjecture}

For a check using only coefficient extraction and integer arithmetic,
we give the partial sum through $m=36$.
Put $f(a,b,c)=[y_1^a y_2^b y_3^c]72L(6y)$,
with $f=0$ for negative indices. These integers are particularly easy
to compute because
\[
 72L(6y)=
 (1-3y_1)^{-3}(1-2y_1-2y_2)^{-1}(1-2y_1-2y_2-2y_3)^{-1}.
\]
For example, extracting first in $y_3$ gives
\[
 f(a,b,c)=\sum_{d=0}^a \binom{d+2}2\,3^d2^{a+b+c-d}
 \binom{a+b-d}b\binom{a+b+c+1-d}{c+1}.
\]
For $a+b+c=m$ and $\sigma\in S_3$ let
$(A,B,C)=(a,b,c)+(\sigma(1)-1,\sigma(2)-2,\sigma(3)-3)$.
Expansion of $\Delta(y^{-1})$ in~\eqref{eq:ratio-contribution} yields
\[
 C_m=\frac{2}{72^2\,36^m}
 \sum_{\substack{a+b+c=m\\a,b,c\ge0}}
 \sum_{\sigma\in S_3}\operatorname{sgn}(\sigma)
 \sum_{i,j=0}^2 6^{i+j}p_{ij}f(a-i,b,c)f(C-j,B,A).
\]
The first two values are $C_0=35/324$ and $C_1=1127/11664$.
Summing through $m=36$ gives
\[
 \sum_{m=0}^{36}C_m
 =\frac{55741576017924494089643409468126622807044908611}
 {111466067646798761942123677787849160803192143872}
 >0.50007.
\]
Nonnegativity of the omitted counts implies $c_4\ge\sum_{m=0}^{36}C_m$.

\subsection{The exact constant}

For the exact answer we sum over all $m$ under the integral for
the constant term. After two variables are integrated out, the
remaining integral can be rationalized.

\begin{proof}[Proof of \eqref{eq:c4}]
Substitute $(y_1,y_2,y_3)=(x,y,1/z)$, so that
$(v_1,v_2,v_3)=(z,1/y,1/x)$. Put
\[
 A_\epsilon=3-x-\epsilon/z,\qquad
 B_\delta=3-z-\delta/x,\qquad \epsilon,\delta\in\{0,1\}.
\]
All contours below are positively oriented unit circles unless
otherwise specified. By \eqref{eq:ratio-contribution} and
\eqref{eq:limit}, $c_4$ is the integral with measure
$dx\,dy\,dz/((2\pi\mathrm i)^3 xyz)$ of
\begin{equation}\label{eq:torus3}
 \frac{2(1-xz)P(x,z)}{(2-x)^3(2-z)^3}
 \frac{(1-x/y)(1-yz)}
 {(A_0-y)(A_1-y)(B_0-1/y)(B_1-1/y)} .
\end{equation}
To justify the summation first scale both triples in $P,L$ by
$\lambda<1$, leaving $\Delta$ unchanged. Constant terms retain
equal total degrees, so this gives $\sum_m C_m\lambda^{2m}$.
As $\lambda\uparrow1$ the only possible singular point is $(1,1,1)$.
At angular distance $s$ from this point the three numerator differences
give $O(s^3)$, while the two potentially vanishing denominators have
real parts at least $c s^2$, uniformly for $\lambda\ge1/2$. The
majorant $O(1/s)$ is integrable in three dimensions. Thus we can
pass to the limit and use iterated integration.

\smallskip\noindent
\emph{The $y$ integral.}
Use partial fractions on each pair of adjacent denominators. For
example,
\[
 \frac{1}{(A_0-y)(A_1-y)}
       =z\left(\frac1{A_1-y}-\frac1{A_0-y}\right).
\]
The second pair gives the analogous factor $x$. For almost every
$x,z$ the
$y$-constant term for a pair $A=A_\epsilon$, $B=B_\delta$ is
\[
 \operatorname{CT}_y
 \frac{(1-x/y)(1-yz)}{(A-y)(B-1/y)}
                   =\frac{1+xz-x/A-z/B}{AB-1},
\]
by geometric expansion. We are left with the integral against
$dz\,dx/(2\pi\mathrm i)^2$ of
\[
 \frac{2(1-xz)P(x,z)}{(2-x)^3(2-z)^3}
 \sum_{\epsilon,\delta=0}^1(-1)^{\epsilon+\delta}
 \frac{1+xz-x/A_\epsilon-z/B_\delta}{A_\epsilon B_\delta-1}.
\]

\smallskip\noindent
\emph{The $z$ integral.}
Fix $|x|=1$, $x\ne1$, and integrate in $z$. The potential residues
at $A_1=0$ cancel on summing over $\delta$, since the singular part
is $x/A_1$ in each case. The $B_\delta$ do not vanish in the closed
disk and the apparent singularity at $z=0$ is removable.
When $\epsilon=0$ the equation $A_0 B_\delta=1$ has no solution
in the disk. When $\epsilon=1$ the equation becomes
\[
       z^2-D z+D/(3-x)=0,\qquad D=3-\delta/x .
\]
It has exactly one root inside the circle. To see this, on $|z|=1$
we have $|A_1B_\delta|>1$, so by Rouch\'e's theorem $z(A_1B_\delta-1)$
has the same number of zeros in the disk as $zA_1B_\delta$, namely one. For $\delta=0$ this root depends analytically
on $x$ throughout $|x|\le1$ by the same strict inequality and
uniqueness. Its residue integrates to zero in $x$. We need only
the root for $\epsilon=\delta=1$, with positive sign. At this root
the numerator in the sum factors as $(1-xB_1)(1-zA_1)$.

\smallskip\noindent
\emph{The remaining integral.}
For $\delta=1$ the radical in the formula for the root is the
square root of
\[
 1-\frac4{(3-x)(3-1/x)}=\frac{3(x-1)^2}{(x-3)(3x-1)} .
\]
Thus we set $w^2=3(3x-1)/(x-3)$ with $w=\sqrt3$ at $x=-1$.
The square root is then $3(x-1)/(w(x-3))$. This gives the parametrization
\[
 x=\frac{3(w^2-1)}{w^2-9},\qquad z=\frac{w(3-w)}{3(w+1)}.
\]
As $w$ traverses the right semicircle $|w|=\sqrt3$ from
$-\mathrm i\sqrt3$ to $\mathrm i\sqrt3$, $x$ traverses the unit
circle once counterclockwise. This follows by applying the
fractional linear map to $w^2$. The root is the inner one since
at $w=\sqrt3$ it is $2-\sqrt3$, and it cannot cross the unit
circle in the interior of the arc. We obtain
\[
 c_4=\frac1{2\pi\mathrm i}\int R(w)\,dw,\qquad
 R(w)=
 \frac{2(1-xz)P(x,z)(1-xB_1)(1-zA_1)}
 {(2-x)^3(2-z)^3(B_1/z^2-A_1)}\,\frac{dx}{dw}.
\]
Here $B_1/z^2-A_1$ is the $z$ derivative of $A_1B_1-1$.

For an explicit check of the remaining algebra put
$J=w^2+15$ and $K=w^2+3w+6$. Direct substitution gives
\[
 R=S'-96\frac{J'}J+96\frac{K'}K+\frac{252}{w+3}
               -\frac{408}{5J}-\frac{204}{5K}
\]
with
\[
 S=-36w+\frac{432}{w+3}
 +\frac{36(w-11)}{K^2}-\frac{1152(w+5)}{J^2}
 +\frac{12(3w+152)}{5K}-\frac{48(21w-55)}{5J}.
\]
There are no poles in the closed right half-disk. Replace the arc
by its vertical diameter, traversed upwards. The endpoint difference
of $S$ is $-1216\mathrm i\sqrt3/5$. The changes of argument of
$J,K,w+3$ are $0,2\pi/3,\pi/3$ respectively, with no change in
modulus. Finally, factoring the two quadratics and integrating up the diameter gives
\[
       \int\frac{dw}{J}=\frac{2\mathrm i}{\sqrt{15}}\log\varphi,
 \qquad
       \int\frac{dw}{K}=\frac{4\mathrm i}{\sqrt{15}}\log\varphi .
\]
Here the roots of $J$ are $\pm\mathrm i\sqrt{15}$ and those of
$K$ are $(-3\pm\mathrm i\sqrt{15})/2$. The first integral uses
$(\sqrt5+1)/(\sqrt5-1)=\varphi^2$, and the second uses
$(3+\sqrt5)/(3-\sqrt5)=\varphi^4$.
Adding the terms and dividing by $2\pi\mathrm i$ proves the formula.
\end{proof}
\begin{corollary}
The limiting ratio $c_4$ is transcendental.
\end{corollary}
\begin{proof}
If $c_4$ were algebraic, then
\[
  (74-c_4)\pi-\frac{816}{5\sqrt{15}}\log\varphi
                    =\frac{608\sqrt3}{5}
\]
would be a nonzero algebraic value of a linear form with algebraic
coefficients in $\log(-1)=\mathrm i\pi$ and $\log\varphi$.
This contradicts Baker's theorem \cite{Baker}.
\end{proof}

For a direct check that $c_4>1/2$, use
$\log\varphi=\operatorname{arctanh}(1/\sqrt5)$ to write
\[
 \sqrt5\log\varphi=\sum_{j\ge0}\frac{5^{-j}}{2j+1}
 \le1+\frac1{15}+\frac1{125}+\frac1{700}.
\]
The bound replaces $2j+1$ by $7$ for $j\ge3$.
Using $\pi>3.14159$ and $\sqrt3>1.73205$ now gives
\[
 c_4=74-\frac{1824+(816/5)\sqrt5\log\varphi}{5\pi\sqrt3}>0.5033.
\]
This completes the proof of Theorem~\ref{th:mono}.

\clearpage
\section{An internal singleton and two ballot words}\label{sec:ballot}

For monotone patterns we have compared one occurrence with
avoidance to leading order. How much of that comparison is needed
to rule out rationality? Section~\ref{sec:transfer} will show
that if $A_p(R_p)$ is finite and the radii agree, even a linear
loss $b_n(p)\le n a_n(p)$ suffices. We first prove finiteness
for a family of principal classes by changing the way we split
the permutation plot.

Fix $p=\alpha\oplus1\oplus\beta$ with both outer parts nonempty.
Write
\[
 u=\alpha\oplus1,\qquad v=1\oplus\beta .
\]
An occurrence of $p$ would have a point with a copy of $\alpha$
strictly southwest and a copy of $\beta$ strictly northeast.
In an avoider we can still ask which points have the southwest
witness. This separates the plot into two parts without marking
an occurrence. We will again record how the parts interleave
in position and value. Reading the values downwards turns their
separation into a ballot condition.

\subsection{The separation of the two orders}

Color a point \emph{red} if it has no copy of $\alpha$ strictly
southwest and \emph{blue} otherwise. In a $p$-avoider the red
subsequence avoids $u$. The blue subsequence avoids $v$, since the
first point of such a $v$ would have a southwest witness completing
$p$. Conversely, if no blue point is southwest of any red point and
the two colors avoid $u$ and $v$, respectively, then the whole
permutation avoids $p$. Indeed, if the singleton of an occurrence
were red then all its southwest points would be red, giving $u$ in
red. If blue, all its northeast points would be blue, giving $v$
in blue.

Let $P$ be the word of colors in position order, and $Q$ the word
of colors in \emph{decreasing} value order. The two words and the
standardized red and blue subsequences determine the permutation.
Here standardization replaces values by their ranks from smallest
to largest. Write $P_R(i)$ for the number of red letters among the
first $i$ letters of $P$, and use $Q_R,P_B,Q_B$ similarly.

\begin{lemma}\label{lem:gap}
In the canonical coloring of any permutation, let $p_t,q_t$ be
the positions of the $t$th blue letter in $P,Q$, respectively.
Then
\begin{equation}\label{eq:gap}
                 p_t\ge q_t+|\alpha|\qquad\text{for all }t .
\end{equation}
In particular $P_R(i)\ge Q_R(i)$ at every prefix.
\end{lemma}
\begin{proof}
Every point southwest of a red point is red. Every blue point has
an entirely red southwest witness, since one can choose a copy of
$\alpha$ ending as early as possible. A blue point of this copy
would have a still earlier witness.

Among the first $t$ blue points in position order, at least one
has decreasing value rank at least $q_t$. Call it $b$. The
$q_t-t$ red points among the largest $q_t$ values are all above $b$
and hence must precede it. Its $|\alpha|$ red witnesses are below it
and also precede it. Thus the $p_t-t$ red points before the $t$th
blue in $P$ include both sets, proving \eqref{eq:gap}. In particular
$P_B(i)\le Q_B(i)$, which is the claimed prefix inequality.
\end{proof}

\subsection{An injection using a single additional point}

For a permutation to split as a skew sum after position $i$, its
first $i$ points must be exactly the $i$ largest. This would give
$P_R(i)=Q_R(i)$. When there are blue points, we will move their
values so that this equality fails at every proper cut.

\begin{proposition}\label{prop:injection}
There is an injection from length-$n$ $p$-avoiders into skew
indecomposable length-$(n+1)$ $p$-avoiders.
\end{proposition}
\begin{proof}
Append a vacant position. Slide each blue value to the next blue
position, moving the last blue to the new final position. Put the
new maximum in the first blue position. If there are no blue
points, simply append the maximum.

In the latter case the input avoids $u$. Any occurrence of $p$
using the new maximum would need a copy of $u$ earlier since
$\beta$ is nonempty. The output ends in its maximum and hence
is skew indecomposable. This also covers the empty input.

Suppose now that there are blue points. Write $r,b$ for the
standardized red and blue subsequences. Keeping each old color
and coloring the new maximum blue gives
\begin{equation}\label{eq:inject}
      P'=P\mathsf B,\qquad Q'=\mathsf B Q,\qquad
      r'=r,\qquad b'=1\ominus b .
\end{equation}
Every old blue moves right and retains its red southwest witness.
The new maximum inherits a witness from the former first blue.
No blue has moved southwest of a red point, so all reds remain
red. Thus the coloring is canonical. The new blue sequence avoids
$v$ because $v$ is skew indecomposable of length at least two.
Red avoidance of $u$ is unchanged, so the output avoids $p$.

Consider a proper cut. If it comes before the original first blue,
the new maximum lies on the right. Otherwise take the last original
blue to its left. Its value has moved to the right of the cut,
but a smaller point in its red witness has stayed on the left.
Either way the cut cannot be a skew cut. One can also see this
from the strict prefix inequality. By \eqref{eq:gap}, for
$1\le i\le n$ we have
\[
 P'_R(i)-Q'_R(i)=1+Q_B(i-1)-P_B(i)\ge1.
\]

For the inverse, if the maximum is final, delete it. Otherwise
recover the colors, remove the maximum, slide each remaining blue
one blue position to the left, and erase the last slot.
\end{proof}

\begin{example}\label{ex:inject}
For $p=1324657$ take $\alpha=132$, $\beta=213$ and
$\pi=1324\ominus1324$. The words are
$P=\mathsf{RRRBRRRB}$ and $Q=\mathsf{BRRRBRRR}$.
The two blue values $8,4$ become $9,8,4$ in the three blue slots.
Figure~\ref{fig:inject} shows why the old skew cut is lost.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.405cm,y=.405cm]
\foreach \s/\n in {0/8,13/9}{
 \begin{scope}[shift={(\s,0)}]
 \foreach \i in {1,...,\n}{
 \draw[gray!20,line width=.27pt] (\i,.5)--(\i,\n+.5);
 \draw[gray!20,line width=.27pt] (.5,\i)--(\n+.5,\i);
 \node[font=\scriptsize] at (\i,0){\i};
 \node[font=\scriptsize] at (-.07,\i){\i};
 }
 \foreach \x/\y in {1/5,2/7,3/6,5/1,6/3,7/2}
 \fill[rust] (\x,\y) circle(2.6pt);
 \draw[gray!85,dashed](4.5,.5)--(4.5,\n+.5);
 \end{scope}}
\foreach \x/\y in {4/8,8/4,17/9,21/8,22/4}
 \fill[navy] (\x-.210,\y-.210) rectangle (\x+.210,\y+.210);
\draw[->,sea,thick](9.5,4.5)--(11.9,4.5);
\node at (4.5,-1) {$5\,7\,6\,8\,1\,3\,2\,4$};
\node at (18,-1) {$5\,7\,6\,9\,1\,3\,2\,8\,4$};
\end{tikzpicture}
\caption{The injection \eqref{eq:inject} fixes all red points
(circles) and moves the blue values (squares) one blue position
to the right. After the move the value $8$ is to the right of
the former skew cut.}\label{fig:inject}
\end{figure}

\subsection{Skew blocks and their weights}

Every nonempty permutation is a unique skew sum of skew indecomposable
permutations, called its \emph{skew blocks}. The cuts are exactly the
indices $i$ where the first $i$ entries are the $i$ largest. For skew
indecomposable $p$ a copy of $p$ cannot straddle such a cut. Thus with
$I_p(z)=\sum_{n\ge1}i_n(p)z^n$ we have
\begin{equation}\label{eq:renewal}
 A_p(z)=\frac{1}{1-I_p(z)} .
\end{equation}
Here $I_p$ is the series denoted by $B_p$ in \cite{B26}.
All patterns $p=\alpha\oplus1\oplus\beta$ in this section are skew
indecomposable. Proposition~\ref{prop:injection} gives
$z A_p(z)\le I_p(z)$ coefficientwise. For $0<z<R_p$, equation
\eqref{eq:renewal} gives $I_p(z)<1$, so $A_p(R_p)$ is finite.
By Pringsheim's theorem \cite[Theorem~IV.6]{FS}, the positive
point $R_p$ is singular. Its finite value excludes a pole, so
$A_p$ is nonrational.

Where does B\'ona need sum indecomposability of $q$ for
$p=1\oplus q\oplus1$? For $|q|\ge2$ his construction
\cite[Sections~2--5]{B26} superimposes staircase decompositions
of the skew blocks and adds a new first point. He shows that a
putative copy of $p$ would occupy two adjacent cells with at least
two points in each. The part in each cell is skew indecomposable
and so comes from one input block. If the blocks were different,
the reading order would split $p$ as a direct sum of two patterns
of length at least two. Removing the first and last points would
then give a nontrivial direct sum in $q$.

Some decomposable $q$ were already covered for avoidance. If $q$
starts with its minimum or ends with its maximum, one can reverse
the initial or final two entries of $p$ without changing $A_p$,
then apply \cite{B20} as in \cite[Section~7]{B26}. For
$q=21\oplus1\oplus21$ neither end has this property. The middle
singleton gives the separation in \eqref{eq:gap}, allowing us to
move the blue points without dividing the plot into cells.

B\'ona's proof of bounded expectation for the number of skew
blocks \cite[Theorem~6.2]{B26} extends to all factorial moments
as follows.

\begin{corollary}\label{cor:blocks}
Suppose $|p|\ge2$, $p$ is skew indecomposable and $a_n(p)\le i_{n+c}(p)$
for some fixed $c\ge1$ and all $n\ge0$. If $K_n$ is the number
of skew blocks of a uniformly random $p$-avoider of length $n$,
there exists $\eta>1$ such that
$\sup_n\mathbb E[\eta^{K_n}]<\infty$.
\end{corollary}
\begin{proof}
Abbreviate $A=A_p$ and $I=I_p$. By B\'ona's bounded-ratio
lemma \cite[Lemma~6.1]{B26} we can choose $D>1$ with
$a_{n+1}(p)\le D a_n(p)$ for all $n$. Since $z^c A\le I$,
we have $z^c A^2\le IA=A-1$ coefficientwise. Consequently
\[
 [z^n]A^2\le a_{n+c}(p)\le D^c a_n(p),\qquad
 A(A-1)\le_{\rm coeff}(D^c-1)A.
\]
Repeated multiplication gives
$A(A-1)^s\le_{\rm coeff}(D^c-1)^s A$. The left side counts
lists of blocks with $s$ blocks marked. Indeed, split immediately
before each marked block, leaving an arbitrary initial list and
$s$ nonempty lists. Thus
\[
 \mathbb E\binom{K_n}{s}\le (D^c-1)^s,\qquad
 \mathbb E[(1+t)^{K_n}]\le\frac1{1-(D^c-1)t}
                \quad(0<t<1/(D^c-1)).\qedhere
\]
\end{proof}

For $p=1\oplus q\oplus1$ with $q$ sum indecomposable and
$|q|\ge2$, B\'ona \cite[Corollary~6.4]{B26} gives the explicit
choice $\eta=2$. The length condition matters. For $p=123$ we have
$\mathbb E[2^{K_n}]=n+1$ \cite[Example~6.5]{B26}.

Why mark blocks? Inserting a new maximum weights the parent
permutations unevenly. Let $d(\pi)$
be the number of gaps where a new maximum can be inserted without
creating $p$, and let $\Delta(\pi,g)$ be the change in block count
in such a gap. Each permutation of length $n+1$ has a unique parent
and gap. Consequently
\[
 \mathbb E K_{n+1}-\mathbb E K_n
   =\frac{\operatorname{Cov}(K_n,d)+
       \mathbb E\!\left[\sum_{g\ {\rm legal}}\Delta(\pi,g)\right]}
          {\mathbb E d}.
\]
Even knowing how insertion changes the block count at most gaps
would leave the covariance term to control. The marked lists
in Corollary~\ref{cor:blocks} count each object with its prescribed
weight directly. In fact, a bound $\mathbb E K_n\le M$ by itself
implies $A_p(A_p-1)\le_{\rm coeff} M A_p$ by marking a single
block, hence $A_p(R_p)\le1+M$.

\section{The coefficient bound and the value at the radius}
\label{sec:bounds}

We return to the coloring for $p=\alpha\oplus1\oplus\beta$ and
write $u=\alpha\oplus1$, $v=1\oplus\beta$. The point of keeping
both words is that the prefix inequality has a cost of order
$1/n$ in the central range. This gives a polynomial improvement
over the exponential growth estimate.

\begin{lemma}\label{lem:ballot}
For all $n\ge0$,
\[
 a_n(p)\le\sum_{j=0}^n
 \frac{n+1}{(j+1)(n-j+1)}
             \binom nj^2 a_j(u)a_{n-j}(v).
\]
\end{lemma}
\begin{proof}
With $j$ reds in each word the reflection principle gives the
number of word pairs satisfying $P_R(i)\ge Q_R(i)$ for all $i$ as
\[
 \binom nj^2-\binom n{j-1}\binom n{j+1}
       =\frac{n+1}{(j+1)(n-j+1)}\binom nj^2 .
\]
Indeed, exchange the two prefixes through the first violation.
The resulting words have $j+1$ and $j-1$ reds and the process
is inverted at the first positive difference. Now apply
Lemma~\ref{lem:gap} and count the two standardized subsequences.
\end{proof}

B\'ona's growth identity \cite[Theorem~4.2]{B07}, in direct-sum
orientation, states that
\begin{equation}\label{eq:split}
                    \sqrt{L_p}=\sqrt{L_u}+\sqrt{L_v}.
\end{equation}
This identifies the last entry of $u$ with the first of $v$.
One obtains this form by complementation as in
\cite[proof of Theorem~8.1]{Bstrict}. We also use $a_n(w)\le L_w^n$
for $|w|\ge2$. Indeed, $w$ is sum or skew indecomposable, so one
of the two operations preserves avoidance. Supermultiplicativity
gives the claim.

\begin{proof}[Proof of the coefficient bound in Theorem~\ref{th:singleton}]
Normalize by $\widehat a_n(w)=a_n(w)/L_w^n\le1$ and set
$\theta=\sqrt{L_u/L_p}$, so $1-\theta=\sqrt{L_v/L_p}$.
With $P_n(j)=\Pr(\operatorname{Bin}(n,\theta)=j)$ the lemma becomes
\begin{equation}\label{eq:moment}
 \widehat a_n(p)\le \sum_{j=0}^n
 \frac{n+1}{(j+1)(n-j+1)}
             P_n(j)^2 \widehat a_j(u)\widehat a_{n-j}(v).
\end{equation}
Choose $\delta>0$ with $\delta<\theta<1-\delta$. The terms outside
$\delta n\le j\le(1-\delta)n$ are exponentially small by the binomial
tail bound. On this interval the prefactor is $O(n^{-1})$, and
$\sum P_n(j)^2\le\max_j P_n(j)=O(n^{-1/2})$ by Stirling's formula.
This proves the coefficient bound.
\end{proof}

More generally, bounds $\widehat a_n(u)=O((n+1)^{-s})$ and
$\widehat a_n(v)=O((n+1)^{-t})$ for $s,t\ge0$ give
$\widehat a_n(p)=O((n+1)^{-s-t-3/2})$, by retaining both factors on the
central interval in \eqref{eq:moment}. Repeated splitting therefore
gives $\widehat a_n(p)=O((n+1)^{-3b/2})$ for a pattern with $b$ internal
singleton summands. Each split uses up one of these summands.

For example, $p=1324657$ gives $u=v=1324$ and $L_p=4L_{1324}$,
as in \cite[Section~9]{Bstrict}. We can even show
$\sum_n(n+1)^2\widehat a_n(p)<\infty$.
On the central interval the prefactor in \eqref{eq:moment} and
$P_n(j)^2$ are both $O(1/n)$. Multiplying by $(n+1)^2$ therefore
bounds the central contribution by a constant times the convolution
of $\widehat a_n(1324)$ with itself. This is summable by B\'ona's bound
$A_{1324}(R_{1324})<2$ \cite[Theorem~5.1]{B26}, and the tails
remain exponentially small.

\subsection{The extra separation in the ballot condition}

The last proof used the weak ballot property alone. Keeping the
full separation of Lemma~\ref{lem:gap} gives a stronger numerical
bound at the radius.

\begin{proposition}\label{prop:radius}
For $\theta=\sqrt{L_u/L_p}$ and any integer $1\le d\le|\alpha|$,
\[
 A_p(R_p)\le\sum_{n=0}^{d-1}n!\,R_p^n+
             \frac{\theta^{2d-1}}{1-\theta}.
\]
In particular $A_p(R_p)<4/3$ when $|p|\ge4$ and
$A_p(R_p)\le21/16$ when $|\alpha|,|\beta|\ge2$.
\end{proposition}
\begin{proof}
Choose the two words independently, each letter red with probability
$\theta$, blue with probability $1-\theta$. A specific pair with
$j$ reds in each word has probability $R_p^nL_u^j L_v^{n-j}$ by
\eqref{eq:split}. This dominates the contribution to $a_n(p)R_p^n$
from that pair.

For $n\ge d$, the first $d$ letters of $P$ and last $d$ letters
of $Q$ must all be red by \eqref{eq:gap}. Delete them. The remaining
words satisfy the weak ballot condition since the positions of
their $t$th blue letters are now $p_t-d$ and $q_t$, respectively.
The probability of the prescribed end letters is $\theta^{2d}$.
Independently, the red excess of the remaining words starts at
zero and must stay nonnegative and return to zero. At each step
it goes up or down with probability $q=\theta(1-\theta)$ each,
and otherwise stays put.

Summing the probabilities of such returns over all lengths,
including zero, gives $1/q$. Indeed, it is the expected number of
visits to zero before first hitting $-1$. From zero the walk is
killed immediately with probability $q$, and otherwise it returns
almost surely, by recurrence of the simple symmetric walk with
the holding steps removed. This gives the claimed tail bound
$\theta^{2d}/q$.

Reverse positions and complement values together if necessary
to arrange $L_u\le L_v$, so $\theta\le1/2$. Every pattern of
length at least three has growth rate at least four, since it
contains a pattern of length three, whose avoiders are counted by
the Catalan numbers. When both outer parts have length at least two,
$R_p\le1/16$. Taking $d=2$ gives
$A_p(R_p)\le1+1/16+1/4=21/16<4/3$.

It remains to consider $|\alpha|=1$ and $|\beta|\ge2$. Then
$L_u=1$. Put $s=\sqrt{L_v}$, so $\theta=1/(1+s)$ and
$R_p=\theta^2$. The bound for $d=1$ is $1+1/s$.

If $|\beta|=2$, then $s=2$ and $a_j(v)\le4^j/4$ for $j\ge1$
by the Catalan formula. Among nonempty word pairs the all-red
pairs have total weight $\sum_{n\ge1}\theta^{2n}=1/8$.
The contribution from every other pair is at most one quarter of
its probability. This gives
$A_p(R_p)\le1+1/8+(1/2-1/8)/4<4/3$.

If $|\beta|\ge3$, then $s\ge\sqrt8$. Indeed, $v$ contains a
pattern of length four. The three avoidance sequences at that
length \cite[Section~1]{CG} have growth rates $9$ for $1234$,
$8$ for $1342$, and greater than $9$ for $1324$
\cite{Regev,B1342,Bstrict}. For $s>3$ we are done. Otherwise
consider the pair $(\mathsf{RB},\mathsf{BR})$ at $n=2$. Since
$a_1(v)=1$ we may subtract from the bound at least
\[
 (s^2-1)R_p^2=\frac{s-1}{(s+1)^3}\ge\frac1{32}
          \qquad(\sqrt8\le s\le3).
\]
Thus $A_p(R_p)\le1+1/\sqrt8-1/32<4/3$ as required.
\end{proof}

Equivalently, $I_p(R_p)<1/4$ if $|p|\ge4$. In this case even
counting each skew block with weight four preserves the coefficient
bound of Theorem~\ref{th:singleton}. In fact, for
$1\le\eta<1/I_p(R_p)$ we have
\[
 a_n(p)\mathbb E[\eta^{K_n}]=[z^n]\frac{1}{1-\eta I_p(z)}
       =O_{p,\eta}\big(L_p^n(n+1)^{-3/2}\big).
\]
Among $j$ blocks some block has size at least $n/j$.
Choose it, sum the weights of all other blocks freely at $R_p$,
and use $i_m(p)R_p^m=O((1+m)^{-3/2})$ for its remaining size $m$.
Thus $R_p^n[z^n]I_p^j\le Cj^{5/2}(n+1)^{-3/2}I_p(R_p)^{j-1}$
for $j\ge1$. Multiply by $\eta^j$ and sum. This estimate bounds
the weighted count. For the expectation alone we used a possibly
smaller $\eta$ in Corollary~\ref{cor:blocks}.

\subsection{How one occurrence changes the number of skew blocks}\label{sec:laws}

Let $K_n^\star$ count skew blocks in a uniformly chosen permutation
of length $n$ containing $p$ exactly once. For increasing $p$ we
can compare $K_n^\star$ with the block count $K_n$ in a uniform
avoider by combining Section~\ref{sec:ratios} with the bound at the
radius.

\begin{proposition}\label{prop:laws}
Let $p=\iota_k$ for $k\ge4$. Write $A=A_p$, $B=B_p$, $R=R_p$ and
\[
 a=A(R),\qquad q=\frac{2B(R)}{c_k a},\qquad d=a-(a-1)s.
\]
Then $0<q<1$. For $0\le s\le4$ we have
\[
 \lim_{n\to\infty}\mathbb E[s^{K_n}]=\frac{s}{d^2},\qquad
 \lim_{n\to\infty}\mathbb E[s^{K_n^\star}]
     =\frac{s}{d^2}\left(1-q+q\frac{s}{d}\right).
\]
Thus the limiting law for one occurrence is obtained by adding to
the limiting avoidance block count an independent variable that is
zero with probability $1-q$ and otherwise geometric on
$\{1,2,\ldots\}$ with success probability $1/a$. In particular
$\mathbb E[K_n^\star]-\mathbb E[K_n]\to2B(R)/c_k>0$.
\end{proposition}
\begin{proof}
Put $F=A-1$ and $D=1-(s-1)F$, so $D(R)=d$.
Giving each skew block weight $s$
changes $A,B$ to
\[
 \frac{1}{1-s I_p}=\frac AD,\qquad
 \frac{s J}{(1-s I_p)^2}=\frac{sB}{D^2},
\]
respectively. Here $J$ counts skew indecomposable permutations with
one occurrence. Every occurrence lies in a single block, so $B=JA^2$.

Write $a_n=a_n(p)$ and put $\ell(H)=\lim_n[z^n]H/a_n$ whenever
this limit exists. We have $\ell(F)=1$ and $\ell(B)=c_k$.
In products of these factors a single factor supplies almost all
of the degree. More precisely,
\[
 \ell(HG)=\ell(H)G(R)+H(R)\ell(G).
\]
The factors converge at $R$ by \eqref{eq:regev} and
Theorem~\ref{th:mono}. Suppose the limits for $H,G$ exist.
Split the convolution at distance $m$ from both ends.
For fixed $j$, $a_{n-j}/a_n\to R^j$, giving the two truncated terms
from the ends. By \eqref{eq:regev} the middle, after division by
$a_n$, is $O(\sum_{j\ge m}j^{-\gamma})$ by bounding the larger
index below by $n/2$. Letting $m\to\infty$ proves the rule.
For instance $\ell(F^j)=jF(R)^{j-1}$.

We can apply the rule term by term to the expansions in powers
of $(s-1)F$. Choosing a largest part as above gives
\[
 \frac{[z^n](F^j+BF^j)}{a_n}\le C(j+1)^{\gamma+1} F(R)^{j-1}
 \qquad(n,j\ge1)
\]
using \eqref{eq:regev} and $b_n(p)=O(a_n)$. Since $F(R)<1/3$,
both geometric expansions converge uniformly after coefficient
normalization for $|s-1|\le3$. Thus $\ell(A/D)=s/d^2$ and
$\ell(sB/D^2)=s c_k/d^2+2s(s-1)B(R)/d^3$. For the second expectation
divide by $c_k$ and use $s-d=a(s-1)$. Uniform convergence on this
complex disk gives convergence of the probabilities by Cauchy's
formula at $s=0$, and of the means by differentiation at $s=1$.

It remains to check $q<1$, since $q>0$ is clear. The limiting
probability of one block in the one-occurrence model is $(1-q)/a^2$.
To see that it is positive, take a $p$-avoider $\tau$ of length $n$
and apply the slide in Proposition~\ref{prop:injection} with
$\alpha=1$ to $\iota_k\ominus\tau$. The proofs of recovery and skew
indecomposability use only the coloring and still apply. The new
blue subsequence is $1\ominus\iota_{k-1}\ominus b$, where $b$
is the standardized blue part of $\tau$ and avoids $\iota_{k-1}$.
The final $k-1$ points of any occurrence must be blue. There is
just one such increasing chain. It starts at the third entry of
the output, whose first three entries are $n+1,n+k+1,n+2$.
Thus its first point has exactly one smaller predecessor, and
$[z^{n+k+1}]J\ge a_n$.
Dividing by $b_{n+k+1}(p)$ and taking limits gives
$(1-q)/a^2\ge R^{k+1}/c_k>0$. Finally $s/d$ generates the stated
geometric law, proving the distributional interpretation.
\end{proof}

\section{Passing from avoidance to one occurrence}\label{sec:transfer}

What survives if the ratio $b_n(p)/a_n(p)$ is unbounded? This
happens even at length three. B\'ona's formula \cite{B132} gives
$b_n(132)=\binom{2n-3}{n-3}$ for $n\ge3$, whereas $a_n(132)$ is
Catalan. The ratio is
\[
 \frac{b_n(132)}{a_n(132)}
     =\frac{(n+1)(n-2)}{4(2n-1)}\sim\frac n8 .
\]
We show that for nonrationality a linear upper bound suffices
whenever $A_p(R_p)$ is finite.

B\'ona and Burstein \cite[Theorem~5.5]{BB} proved that $B_p$ is
nonrational for $p=321\ominus\rho$, or equivalently by
complementation for $p=123\oplus\rho$ with arbitrary $\rho$.
We consider patterns with at least one singleton direct summand,
possibly at an end. For an initial singleton the bound
$b_n(p)=O(n a_n(p))$ already follows by complementation from
Waite \cite[Theorem~3.3]{Waite2} with a first skew summand of length
one. Symmetry gives a final singleton. The following variant of
Waite's move allows an interior singleton as well and gives the
explicit factor $n-k+1$.

\begin{proposition}\label{prop:move}
Let $p$ have length $k\ge3$ and write $p=\alpha\oplus1\oplus\beta$,
allowing either outer pattern to be empty. Then for $n\ge k$,
\begin{equation}\label{eq:one-linear}
       a_{n-k}(p)\le b_n(p)\le (n-k+1)a_n(p).
\end{equation}
Consequently $B_p$ has radius $R_p$, and if $A_p(R_p)<\infty$
then $B_p$ is nonrational.
\end{proposition}
\begin{proof}
A skew sum of $p$ with a $p$-avoider gives the lower bound,
since $p$ is skew indecomposable. For the upper bound assume
$\beta$ nonempty by reversing positions and complementing values
together, if needed. Write the unique occurrence as $U x V$,
where $x$ represents the singleton, and let $y$ be the first
point of $V$. Move $x$ immediately after $y$ and record its old
position $i$. There are at most $n-k+1$ possible values of $i$,
since the occurrence has $|\alpha|$ entries before $x$ and
$|\beta|$ entries after it.

For example, take $p=1324$ with the first point as the singleton.
The unique occurrence in $516324$ has values $1,3,2,4$.
Moving $1$ immediately after $3$ gives $563124$ with mark $i=2$.

Any new occurrence must use $x$. If it used $x$ in its $\alpha$
part or as its singleton, its $\beta$ part $V'$ would follow $y$
and lie entirely above $x$. But $U x V'$ would then be a second
occurrence in the input. If it used $x$ in its $\beta$ part, its
prefix $U'd$ ending at the singleton $d$ would lie below $x$.
This prefix would precede $y$, since $y>x$ and $y$ immediately
precedes $x$. Then $U'dV$ would give a second occurrence in the
input. Both cases are impossible, so the output avoids $p$.

Suppose two preimages of the same output with the same mark $i$
have moved values $x<x'$. In the second preimage call the chosen
suffix $V'$. In the output all its entries are at or after position
$i$ and are larger than $x'$. Moving $x$ back to position $i$
therefore puts $V'$ strictly after $x$, so $U x V'$ occurs in
the first preimage. This differs from $U x V$, since the first
points of $V,V'$ are the immediate predecessors of the distinct
moved values in the output. This contradiction proves injectivity
since specifying the moved value recovers the input.

The inequalities imply equality of radii. If $A_p(R_p)$ is finite,
then
\[
  \int_0^{R_p} \frac{B_p(t)}{t}\,dt
       =\sum_{n\ge1} b_n(p)R_p^n/n\le A_p(R_p)<\infty.
\]
At $R_p$ the series $B_p$ is singular by Pringsheim's theorem.
A pole would make this integral diverge.
\end{proof}

This proves nonrationality of the one-occurrence series in
Theorem~\ref{th:singleton}. It also applies to B\'ona's family
$p=1\oplus q\oplus1$ with $q$ sum indecomposable. Choose the
initial singleton, so $\alpha$ is empty and $\beta=q\oplus1$.
The bound $A_p(R_p)\le2$ from \cite[Theorem~5.1]{B26} makes
the integral at most two, despite the factor $n-k+1$ in
\eqref{eq:one-linear}. In particular $B_{1324}$ is nonrational.
For this pattern the only singleton summands are at the ends.

A further case is when $p$ has a direct summand of size one
and either starts above its minimum or ends below its maximum.
Then $B_p$ is nonrational. Indeed, as observed after
\cite[Theorem~6.2]{B26}, prepending a new minimum in the first
case or appending a new maximum in the second gives
$a_n(p)\le i_{n+1}(p)$. Thus $A_p(R_p)<\infty$ by
\eqref{eq:renewal}, and Proposition~\ref{prop:move} applies.

\clearpage
\section{A reduction for a general direct sum}\label{sec:shape}

For the avoidance conjecture, Theorem~\ref{th:singleton} and
B\'ona's theorems \cite{B20,B26} leave the following family to
examine, up to symmetries and further coincidences of avoidance
sequences.
\[
    1\oplus t_1\oplus\cdots\oplus t_m\oplus1,\qquad
    m\ge2,\qquad |t_i|\ge2,\qquad t_i\ \text{sum indecomposable}.
\]
Indeed, split the middle pattern at all its direct-sum cuts.
A single component gives B\'ona's family, and a component of size
one gives our ballot argument. The shortest remaining possibility
is $132546=132\oplus213$.

The blue shift of \eqref{eq:inject} can fail here. For example,
the permutation $1536247$ avoids $132546$, as one sees by checking
the seven choices of a deleted position. The points with a $132$
to their southwest are in positions $4,6,7$. Their values $6,4,7$
form a $213$. The witness $1,5,3$ of the first blue reaches above
$4$, so it cannot serve the full triple. Shifting the blue values
and introducing a new maximum gives $15382647$. Now $1,3,2$ lies
strictly southwest of the entire triple $6,4,7$, giving the
forbidden pattern. B\'ona's map encounters a different obstruction
for the same pattern \cite[Example~7.1]{B26}.

For $p=A\oplus B$, with $|A|\ge2$ and $B$ nonempty, we seek
the injection in Corollary~\ref{cor:blocks}. Fixing the part of the
plot needed to detect $B$ leaves a filling problem for $A$ alone.
The key is that \emph{every} admissible filling in the enlarged board
below gives a skew indecomposable permutation.

A Ferrers board $D$ is a set of cells in a square grid, with
coordinates increasing to the right and upwards, closed under
moving left or down. A transversal places
one point in every column and every row, all in $D$. An occurrence of
$A$ in the board must have the northeast corner of its bounding
rectangle in $D$. Write $T_A(D)$ for the number of transversals
avoiding such occurrences. Write $D^{+d}$ for the board obtained by
adjoining $d$ full columns on the left and $d$ full rows at the bottom,
including their intersections.

\begin{theorem}\label{th:lift}
Let $|A|\ge2$ and let $B$ be nonempty. Suppose for some fixed $d\ge1$ that
\begin{equation}\label{eq:lift}
                  T_A(D^{+d})\ge T_A(D)
\end{equation}
on every Ferrers board admitting a transversal, including the empty
board. Then for $p=A\oplus B$ and every $n\ge0$,
\[
                     i_{n+d}(p)\ge a_n(p).
\]
In particular $A_p(R_p)<\infty$ and $A_p$ is nonrational.
\end{theorem}

\begin{proof}
Take a $p$-avoider $\tau$ of size $N=n$ that contains $B$.
In the grid $[N]^2$ form the \emph{shadow}
\[
  S=\{(i,j):\text{there is a copy of $B$ strictly northeast
                      of $(i,j)$ in $\tau$}\}.
\]
Let $V$ consist of the plotted points outside $S$. Every cell of $S$ has a witness entirely in
$V$. Indeed, if a witness uses a point in $S$, replace the entire
witness by a copy strictly northeast of that point. Each replacement
strictly increases the smallest position, so the procedure terminates.
Consequently $V$ determines $S$. Refilling $S$ does not change $S$,
since any new witness involving a refilled point can be replaced
by its witness in $V$.

Delete the rows and columns occupied by $V$, obtaining a reduced board
$D$ with a transversal. The original permutation avoids $A\oplus B$
exactly when this transversal avoids $A$ in the board sense. Indeed
the bounding rectangle of the $A$ part of any occurrence is covered
by the $B$ part, and conversely every covered rectangle admits a
common $B$ witness. The coordinate compression preserves this test.

Now enlarge both coordinate sets to $\{1-d,\ldots,0,1,\ldots,N\}$,
keeping $V$ in place. Every old row retained in $D$ already has
a point of $S$ and hence a witness in $V$ above that row. The same
holds for retained columns, with a witness to the right. Every
intersection of a new row and new column also has a witness,
since $\tau$ contains $B$ and a copy can be chosen entirely in $V$.
Consequently, after deleting the rows and columns occupied by
$V$ we obtain exactly $D^{+d}$. Any $A$-avoiding transversal
there gives an $(A\oplus B)$-avoider, with unchanged exterior $V$.

We verify that every output is skew indecomposable. Take any cut
after $l$ positions of the enlarged grid, $1\le l<N+d$.
In the original $\tau$ at least one of the $\min(l,N)$ largest
values lies to the right of that cut, since at most $\max(l-d,0)$
old positions are on its left. This point belongs to the top $l$
rows of the enlarged grid. If it is in $S$, a point of its exterior
witness lies still farther northeast. Thus in either case a point
of $V$ to the right of the cut lies in the top $l$ rows. A skew
cut would require all of those rows to be on the left.

For each fixed exterior choose an injection of the two sets of
transversals by lexicographic rank, possible by \eqref{eq:lift}.
The output recovers $V$ by the shadow test, and hence $D$ and the
original transversal by rank.

If $\tau$ is nonempty and avoids $B$, use $\delta_d\oplus\tau$,
where $\delta_d$ is decreasing of length $d$. The result
is skew indecomposable and deletion of the prefix recovers the
input. No plotted point lies in its shadow, since all points
strictly northeast of a plotted point come from the input. This
gives avoidance of $p$ and distinguishes these outputs from the
others, which have at least $d$ points in the shadow.

For the empty input use a singleton followed in direct sum by
$d-1$ decreasing entries. This is skew indecomposable and avoids
$p$ since no entry has two smaller predecessors. Finally
$x^d A_p(x)\le I_p(x)<1$ for $0<x<R_p$ by \eqref{eq:renewal},
proving the result.
\end{proof}

When $A$ starts above its minimum, \eqref{eq:lift} holds with
$d=1$ by placing a point in the new southwest corner. For $A=12$
or $21$ there is exactly one avoiding transversal in any board
admitting a transversal. Read columns from right to left. We must
use the smallest available row of each column for $12$-avoidance
and the largest for $21$-avoidance, since any other choice forces
a forbidden pair. Each choice allows completion because the
remaining columns are at least as tall.

\subsection{A board for the pattern \texorpdfstring{$132546$}{132546}}

Take $A=132$, $B=213$ and $\pi=4162537$. The largest possible
minimum of a $213$ strictly to the right of each column is, in
order, $5,5,3,3,0,0,0$, with zero for no witness. The points in
the shadow are $4,1,2$ in positions $1,2,4$. Deleting the rows
and columns of the exterior points leaves rows and columns
$1,2,4$ and a board of heights $(3,3,2)$. In lexicographic order
its four transversals are $132,231,312,321$. All avoid $132$ in
the board sense. In the first one the northeast corner of the
bounding rectangle is outside the board.

For $d=1$ the enlarged board has heights $(4,4,4,3)$ and thirteen
admissible fillings, beginning $1243,2143,2341$. The original
filling $312$ has rank three, so take $2341$. The available rows
and columns are now $0,1,2,4$, so the four values, in order, are
$1,2,4,0$. Restoring the exterior points gives
$(1,2,4,6,0,5,3,7)$ before standardization, as in
Figure~\ref{fig:board}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.44cm,y=.44cm]
\foreach \s/\lo in {0/1,13.5/0}{
  \begin{scope}[shift={(\s,0)}]
  \fill[sea!13] (\lo-.5,\lo-.5)--(4.5,\lo-.5)--(4.5,2.5)
            --(2.5,2.5)--(2.5,4.5)--(\lo-.5,4.5)--cycle;
  \foreach \i in {\lo,...,7}{
    \draw[gray!55,thin] (\i-.5,\lo-.5)--(\i-.5,7.5)
                         (\lo-.5,\i-.5)--(7.5,\i-.5);
    \node[font=\scriptsize] at (\i,\lo-1.05) {\i};
    \node[font=\scriptsize] at (\lo-1.05,\i) {\i};
  }
  \draw[gray!55,thin] (\lo-.5,7.5)--(7.5,7.5)--(7.5,\lo-.5);
  \draw[sea,thick] (\lo-.5,4.5)--(2.5,4.5)--(2.5,2.5)
                   --(4.5,2.5)--(4.5,\lo-.5);
  \foreach \x/\y in {3/6,5/5,6/3,7/7}{
    \draw[rust,thick] (\x-.2,\y-.2) rectangle (\x+.2,\y+.2);
  }
  \end{scope}}
\foreach \x/\y in {1/4,2/1,4/2,13.5/1,14.5/2,15.5/4,17.5/0}{
  \fill[navy] (\x,\y) circle(2.65pt);
}
\draw[->,sea,thick] (4,-.85)--node[right,font=\small] {delete exterior} (4,-3.55);
\draw[->,sea,thick] (17,-3.15)--node[right,font=\small] {restore exterior} (17,-1.7);
\begin{scope}[shift={(4,-6)},scale=1.27]
 \begin{scope}[shift={(-1.5,-1.5)}]
 \fill[sea!13] (0,0)--(3,0)--(3,2)--(2,2)--(2,3)--(0,3)--cycle;
 \foreach \i in {0,...,3}{
  \draw[gray!65,thin] (\i,0)--(\i,3) (0,\i)--(3,\i);
 }
 \draw[sea,thick] (0,3)--(2,3)--(2,2)--(3,2)--(3,0);
 \foreach \x/\y in {1/3,2/1,3/2}{\fill[navy] (\x-.5,\y-.5) circle(2.65pt);}
 \end{scope}
\end{scope}
\draw[->,rust,thick] (6.6,-6)--node[above,font=\small] {preserve rank $3$} (13.7,-6);
\begin{scope}[shift={(17,-6)},scale=1.27]
 \begin{scope}[shift={(-2,-2)}]
 \fill[sea!13] (0,0)--(4,0)--(4,3)--(3,3)--(3,4)--(0,4)--cycle;
 \fill[rust!13] (0,0)--(4,0)--(4,1)--(1,1)--(1,4)--(0,4)--cycle;
 \foreach \i in {0,...,4}{
  \draw[gray!65,thin] (\i,0)--(\i,4) (0,\i)--(4,\i);
 }
 \draw[sea,thick] (0,4)--(3,4)--(3,3)--(4,3)--(4,0);
 \foreach \x/\y in {1/2,2/3,3/4,4/1}{\fill[navy] (\x-.5,\y-.5) circle(2.65pt);}
 \end{scope}
\end{scope}
\node at (4,-9.25) {$312$};
\node at (17,-9.25) {$2341$};
\end{tikzpicture}
\caption{The shaded region of each upper plot is its shadow.
Deleting the rows and columns of the exterior points (squares)
gives the boards below. The new left column and bottom row are
shaded in orange.}\label{fig:board}
\end{figure}

\paragraph{An open question.}
For every Ferrers board $D$ admitting a transversal, do we have
\[
                        T_{132}(D^{+1})\ge T_{132}(D)\,?
\]
By Theorem~\ref{th:lift} this would give B\'ona's desired
length-$(n+1)$ injection \cite[Section~7]{B26} for $132546$ and
for every $132\oplus B$ with $B$ nonempty. For $132546$ it would
also imply nonrationality of the one-occurrence series by
Proposition~\ref{prop:move}. Only the numbers
of admissible fillings need to be compared. A proof can allow
the old points to change their relative order.

\clearpage
\appendix
\section{Any fixed number of monotone subsequences}\label{app:fixed}

We now prove Theorem~\ref{th:fixed}. Let $e_{n,k,r}$ count
permutations with exactly $r$ increasing subsequences of length $k$.
For fixed $k\ge3$ and $r\ge0$ we will express
$\sum_n e_{n,k,r}t^{2n}$ as a finite sum of constant terms. In
Section~\ref{sec:unique-diagonal} each unmarked point had to lie
on one of two sides of the unique marked chain. With several
chains we record one side for each chain. This gives more parts
but leaves the same bound on the total number of ranks per gap.

\subsection{Which ranks can a point use?}
Mark the union of the $r$ increasing subsequences. The permutation
formed by the marks has size $m\le kr$. It must have exactly $r$
increasing chains of length $k$, which may overlap, and each mark
must lie on one of them. There are finitely many possibilities,
just the empty permutation for $r=0$. Since the full permutation
recovers its marks, we can fix one possibility and its set
$\mathcal C$ of chains of length $k$.

Write $h=k-1$. Call unmarked points \emph{free}. We may insert free
points without creating new chains of length $k$ precisely when they admit ranks $a(p)\in[h]$ increasing
strictly along increasing chains of free points and satisfying, for
each $C\in\mathcal C$,
\begin{equation}\label{eq:cross}
 I_C(p)<a(p)<J_C(p)\qquad\text{or}\qquad J_C(p)<a(p)<I_C(p).
\end{equation}
Here $I_C,J_C$ count marks of $C$ to the left of and below $p$,
respectively. For necessity let $a(p)$ be the length of a longest
increasing chain ending at $p$ in the full plot. The first
$\min(I_C,J_C)$ points of $C$ can precede $p$, whereas the last
$k-\max(I_C,J_C)$ can follow a chain ending there. Thus
\[
 1+\min(I_C,J_C)\le a(p)\le h-(k-\max(I_C,J_C)),
\]
as required.

Conversely, let $u(b),v(b)$ be the longest lengths ending and
starting at a mark $b$ among marks alone. Then $u(b)+v(b)\ge k+1$.
Concatenating two such chains and selecting $k$ terms, we can retain
$\min(u(b),k)$ terms up to and including $b$, or, in a different
selection, $\min(v(b),k)$ terms from $b$ onwards. By \eqref{eq:cross},
if $b$ is southwest of $p$ then $a(p)>\min(u(b),k)$, forcing
$a(p)>u(b)$ since $a(p)<k$. If $b$ is northeast of $p$, the second
selection gives $\max(I_C(p),J_C(p))\le k-\min(v(b),k)$.
Thus $v(b)\ge k$ is impossible, and $a(p)\le h-v(b)<u(b)$.
Assigning rank $u(b)$ to each mark now makes ranks strictly increasing on every chain.
Up to its last free point $p$ a chain has at most $a(p)$ terms.
If a mark $b$ follows next, at most $v(b)$ terms remain, so the
total is at most $h$.

Call the list of choices in \eqref{eq:cross} a \emph{signature}.
It is determined by the point. Comparable free points of different
signatures already have ranks in strict order. For a change from
the first alternative to the second,
$a(p)<J_C(p)\le J_C(q)<a(q)$, and the reverse change uses $I_C$.
We may therefore count each signature separately and interleave
the results in the position and value gaps of the marks.

\begin{example}
Let $k=3$ and take $456123$ as the marked permutation. Its two
chains are $456$ and $123$. A free point inserted between the
blocks in both orders has $(I_C,J_C)=(3,0)$ for the first chain
and $(0,3)$ for the second. Its signature therefore uses both
alternatives, and either rank $1$ or $2$ is available.
\end{example}

For rank $a$ the first alternative puts $p$ left of $c_a$ and
above $c_{a+1}$, the second right of $c_{a+1}$ and below $c_a$,
where $C=(c_1,\ldots,c_k)$. Intersecting these requirements gives
one interval of positions and one of values. Discard infeasible ranks.
Within a signature, both endpoints of both intervals are nondecreasing
in rank. Hence the ranks available in a position gap form a consecutive
list. As positions advance we drop an initial segment and append
new ranks at the end.

Two observations will control the denominators. Across all signatures
a position gap allows at most $h$ ranks, since $I_C$ and $a$ force
the choice for every $C$. If all $h$ occur, each $I_C$ is $0$ or $k$,
since an intermediate value forbids the corresponding rank. Thus
all $h$ belong to a single signature. Distinct such gaps have
different signatures, since each intervening mark belongs to some
$C$. Both observations also hold for value gaps.

\subsection{Following the ranks through one gap}
As in Lemma~\ref{lem:unique-flag-ct}, represent values by real
numbers between $0$ and $B$, with marks at fixed cuts. Within one signature,
read positions from left to right, using the least feasible rank.
This greedy choice succeeds whenever a solution exists, since by
induction it uses ranks no larger than in any fixed solution.

For a rank with value interval $(L_i,U_i)$, start $x_i$ at $U_i$
when it becomes available, and keep the minimum of $x_i$ and all
values assigned to it. Number the active ranks $1,\ldots,d$ in order.
New coordinates start at least as large as all
surviving ones. The following update preserves this order. A new value $w$ takes the
first $i$ with $w<x_i$, provided $w>L_i$. Indeed, earlier ranks fail
either their upper bound or the chain condition. Ranks already
dropped are smaller, and all values assigned to active ranks
$\ge i$ exceed $w$. If $w\le L_i$, no later rank can help.
As $x_i$ only decreases, we may impose $x_i>L_i$ just when the
rank is dropped, dropping all remaining ranks at the end.

With $x_0=0$ the operator for a single point is therefore
\[
 (Tf)(x)=\sum_{i=1}^d\int_{x_{i-1}}^{x_i}
 f(x_1,\ldots,x_{i-1},w,x_{i+1},\ldots,x_d)\,dw.
\]
To pass from one gap to the next we need the distribution of the
new coordinates. On $y>0$ put
$K_j(x,dy)=\mathbf1_{y<x}(x-y)^{j-1}dy/(j-1)!$ for $j>0$,
$K_0(x,dy)=\delta_x(dy)$, a unit mass at $x$, and $K_j=0$ for $j<0$.
Let $\Omega=\{0<y_1<\cdots<y_d\}$. The shifted indices in the
next formula have a counterpart in determinantal transition
kernels for interacting particles \cite{DW}. We give a direct proof.

\begin{lemma}\label{lem:transition}
For $x\in\Omega$ and bounded measurable $f$, writing
$M=(m_1,\ldots,m_d)\in\mathbb Z_{\ge0}^d$ and $|M|=\sum_i m_i$, 
\[
 (T^n f)(x)=
 \sum_{\sigma\in S_d}\operatorname{sgn}(\sigma)
 \sum_{|M|=n}\binom{n}{M}
 \int_{\Omega} f(y)\prod_{i=1}^d
 K_{m_i+\sigma(i)-i}(x_i,dy_{\sigma(i)}).
\]
\end{lemma}

\begin{proof}
If $\sigma(i)<i$, some $i'<i$ has $\sigma(i')>\sigma(i)$, forcing
$y_{\sigma(i)}<y_{\sigma(i')}\le x_{i'}\le x_{i-1}$.
Thus $K_0$ contributes only for a fixed point with $m_i=0$, proving
the formula for $n=0$. Now apply $T$. In row $i$ set $j=m_i+\sigma(i)-i$. Inside the
product on $\Omega$ we can use
\[
 \int_{x_{i-1}}^{x_i} K_j(w,dy)\,dw
 =K_{j+1}(x_i,dy)-K_{j+1}(x_{i-1},dy).
\]
This is immediate for $j\ge0$, including the moving mass at $j=0$,
and for $j<-1$. At $j=-1$ it holds only inside the product.
Indeed $\sigma(i)<i$, so the strict inequality just proved excludes
both masses. The endpoint $0$ contributes nothing.

At the lower endpoint for $i>1$, rows $i-1,i$ both start at
$x_{i-1}$. Their indices are
\[
 m_{i-1}+\sigma(i-1)-(i-1),\qquad m_i+\sigma(i)-(i-1).
\]
Swapping both their $m$'s and their images under $\sigma$ thus
cancels the terms in pairs. The upper endpoint increments
$m_i$ by one. Summing over $i$ gives the multinomial coefficient
for $n+1$.
\end{proof}

\begin{example}\label{ex:transposition}
Let $d=n=2$. Where both coordinates change, the identity
permutation and $M=(1,1)$ give density two on $0<y_1<y_2$ with
$y_i<x_i$. Updating the first coordinate before the second works
throughout this region. Updating the second first requires
$y_2>x_1$. The transposition with $M=(0,2)$ gives two factors
$K_1$ and subtracts exactly one on $0<y_1<y_2<x_1$.
\end{example}

\subsection{Counting the orders of the values}
Apply Lemma~\ref{lem:transition} in each position gap for each
signature. When no rank of that signature is active, only the
empty list is possible. First suppose the upper bounds within
each signature are strictly increasing.
For each transition fix $\sigma$ and the fixed points using $K_0$.
These simply pass a coordinate unchanged. Each other row gives an
edge $e$ from $x_i$ to the strictly smaller $y_{\sigma(i)}$. Put
$c_e=\sigma(i)-i-1$. The density is the volume of
$m_i+c_e\ge0$ ordered auxiliary values between the two ends of the
edge, times $dy_{\sigma(i)}$.

Choose a joint strict order of the new integrated endpoints relative
to one another and to all cuts. Retain the orders respecting the
coordinate order, edge directions and tests at rank removal. These
are finite choices independent of the $m_i$. The endpoints subdivide
each value gap into subintervals $J$. Let $E$ be the set of edges,
$E_g$ those of position gap $g$, and $D_J$ those spanning $J$.
The contribution to $\sum_n e_{n,k,r}t^{2n}$ is
\begin{equation}\label{eq:multi}
 \pm t^{2m+|E|}\operatorname{CT}_X
 \left(\prod_{e\in E}X_e^{c_e}\right)
 \prod_g\frac{1}{1-t\sum_{e\in E_g}X_e}
 \prod_J\frac{1}{1-t\sum_{e\in D_J}X_e^{-1}},
\end{equation}
where the sign is the product of the signs in the transitions.
There are at most $h(m+1)$ edges since each position gap has at
most $h$ available ranks.

Here is why the factors in \eqref{eq:multi} count the right orders.
For each edge write $m_e=m_i$ with $i$ local to its transition.
The position factor for gap $g$ produces the multinomial
coefficient for a word using edge $e$ exactly $m_e$ times for
each $e\in E_g$. This combines the coefficients in
Lemma~\ref{lem:transition} with the interleavings of the
signatures. The factor for $J$ interleaves the auxiliary lists
within that subinterval. Once we know how many values of an edge
lie in each subinterval, their order along the edge is forced.

The constant term imposes exactly $m_e+c_e$ auxiliary values per
edge, in particular requiring this number to be nonnegative.
Since the shifts $\sigma(i)-i$ sum to zero in each transition and
vanish on unchanged rows, we have $\sum_e c_e=-|E|$.
Thus adding the $|E|$ integrated endpoints balances the position
and value totals. In a value gap of length $v$, each order of
$q$ integrated numbers contributes $v^q/q!$, just as for the
original free points. Varying $B$ and the marked cuts gives
independent gap lengths. Comparing coefficients in these lengths
and summing over counts proves \eqref{eq:multi}.

For example, consider the transposition in Example~\ref{ex:transposition}.
Its two edges have shifts $0,-2$ and $M=(0,2)$.
The position word supplies $t^2X_2^2$, which cancels the Laurent
factor $X_2^{-2}$ in the constant term. There are no auxiliary
values, and the two integrated endpoints supply $t^2$.
The resulting contribution for the two points has weight $-t^4$.
An edge in this signed volume calculation need not represent an
individual free point.

For equal upper bounds perturb them slightly to the left in rank
order, keeping the marked cuts and lower bounds fixed. At each fixed degree the
accepted volume converges to the original by bounded convergence,
since all comparisons stabilize off a set of measure zero. On the
expanded side, orders putting any integrated or auxiliary value
in a shrinking interval disappear. The others give exactly
\eqref{eq:multi} after merging the cuts, keeping unchanged coordinates
at a common bound in rank order.

\subsection{The factors at the radius}
Call a position set $E_g$ of size $h$ full. By the gap observations
above, full sets are disjoint and each has a different signature.
For $w\in J$, follow the edges and unchanged coordinates through
the successive gaps. They form weakly decreasing paths from the initial
upper bounds to the values at removal. The edges can permute
the ranks, so we count starts and ends separately. Within each
signature the number of edges crossing $w$ equals the number
of starts above $w$ minus the number of ends above $w$.
Each rank ends above its lower bound. Hence this difference is at most
\[
 \#\{i:U_i>w\}-\#\{i:L_i>w\}=\#\{i:L_i<w<U_i\}.
\]
Here $i$ runs through all ranks of that signature. Thus $|D_J|\le h$.
If equality holds, all its edges have one signature. If in addition
they all belong to full sets, $D_J$ must equal one full set.
No such set can occur twice. The two subintervals would lie in the
same value gap by the uniqueness of its signature among gaps with
all ranks. All $h$ edges would span the intervening endpoints. The
edge entering any such endpoint would be an extra crossing immediately
above it, a contradiction.

Scale $X_e$ to $(1+\epsilon)X_e$ off the full sets, with
$\epsilon>0$ small enough that $(1+\epsilon)(h-1)<h$. Constant terms are unchanged, including
with any fixed monomial shift. At $t=1/h$ all geometric factors now
have total ratio strictly below one at $X=\mathbf1$, except a full
position factor and at most one matching inverse factor per full
set. Sum the other factors absolutely. On each remaining disjoint
set, \eqref{eq:logpair} gives at most logarithmic growth for $h\ge3$,
uniformly in the shift. To combine the finitely many terms use
disjoint variables and the product denominator. Each shifted
reciprocal constant term then factors, giving at most a fixed power
of a logarithm.

Finally a skew sum of $r$ copies of $\iota_k$ and any avoider has
exactly $r$ occurrences. Thus for $h\ge3$ the radius in $t$ is
exactly $1/h$ by \eqref{eq:regev} and the preceding estimates.
As in Section~\ref{sec:unique-transcendence}, Pringsheim's theorem
and Theorem~\ref{thm:ct-majorant} give transcendence. For every $h$
the diagonal argument of Section~\ref{sec:unique-diagonal} applies
to \eqref{eq:multi} after clearing the Laurent numerator with a
sufficiently large monomial. The substitution $t=\sqrt z$
gives D-finiteness in $z$. Complementation gives the decreasing
case, completing the proof of Theorem~\ref{th:fixed}.

\clearpage
\pdfbookmark[1]{References}{bibliography}
\end{document}